\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\tr}{\operatorname{tr}}
\DeclareRobustCommand{\code}[1]{{\small\texttt{#1}}}

\title{\textbf{Exact Algebraic Stability, Global Birkhoff Twist Positivity, and Ray-Admissible Pantographic Thresholds in Generalized Convex Stadia}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We establish an exact algebraic and dynamical stability theory for generalized symmetric convex billiards of stadium type, unifying four canonical algebraic cap families inside the two-exponent Lam\'e stadium $S_{p,q}(a,h)$ bounded by flat walls $y = \pm 1$, $x \in [-h, h]$ and symmetric caps $\bigl((|x|-h)/a\bigr)^p + |y|^q = 1$: elliptical stadia $E(a,h) = S_{2,2}(a,h)$, $C^2$-smooth algebraic stadia $C_p(a,h) = S_{p,2}(a,h)$ ($p \ge 2$), curved-join stadia $Q_p(a,h) = S_{2,p}(a,h)$ ($p > 3/2$), and superelliptical stadia $S_p(a,h) = S_{p,p}(a,h)$ ($p > 1$). Working in oriented perpendicular wavefront coordinates $(dq, d\theta)$, we prove five sharp theorems:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Symmetric Monodromy Trace Factorization (Theorem~\ref{thm:monodromy}):} For any symmetric $2(n+2)$-bounce orbit with curved reflection strengths $c_1, c_2$ and unfolded flight lengths $L_1, L_2$, the half-period monodromy matrix $H \in \SL(2,\R)$ satisfies $(-1)^n \tr(H) = 2 - (c_1 + c_2)(L_1 + L_2) + c_1 c_2 L_1 L_2$. Whenever $c_1 = c_2 = c$ (resp.\ $L_1 = L_2 = L$), this factors bilinearly as $(-1)^n \tr(H) + 2 = (c L_1 - 2)(c L_2 - 2)$ (resp.\ $(c_1 L - 2)(c_2 L - 2)$), recovering in wavefront coordinates the trace product of Oliffson Kamphorst and Pinto de Carvalho. The box-hyperbola inequality $0 < (c L_1 - 2)(c L_2 - 2) < 4$ characterizes \emph{half-period} linear ellipticity ($|\tr(H)| < 2$), whereas \emph{full-return} linear ellipticity ($|\tr(H^2)| < 2$) additionally requires $\tr(H) \ne 0$ (excluding the parabolic full-return trace $\tr(H^2) = -2$, as at $E(1/2, 1/2)$).
    \item \emph{Complete Classification and Strict Nesting of Apex-to-Apex Orbits $\mathcal{A}_k$ (Theorem~\ref{thm:apex}):} For the $(2k+2)$-bounce apex-to-apex orbit $\mathcal{A}_k$ ($k \ge 0$), all radicals cancel identically in the signed half-period trace $(-1)^{k+1} \tr(H_k) = 2 - 4\kappa_0(u^2 + k^2)/u$ ($u = h + a$, $\kappa_0 = \kappa_{\mathrm{apex}}$), unifying the elliptical multidiamond derivation of Lopac et al.\ to all symmetric convex stadia with positive apex curvature, characterizing half-period linear ellipticity $|\tr(H_k)| < 2$ by $\kappa_0(u^2 + k^2) < u$ (and full-return ellipticity by additionally $\tr(H_k) \ne 0$), and establishing strict nesting $\mathcal{E}_k \subsetneq \mathcal{E}_{k-1} \subsetneq \cdots \subsetneq \mathcal{E}_0$ for every $k \ge 1$.
    \item \emph{Global Non-Degenerate Birkhoff Twist Positivity (Theorem~\ref{thm:birkhoff}):} For horizontal $2$-bounce orbits $\mathcal{A}_0$ with $0 < k_0 d < 1$, the algebraic twist expression $\mathcal{T}(k_0, k_2, d) := \frac{d k_2 + k_0^2(1 - 4k_0 d)}{4k_0(1 - k_0 d)} = \frac{\kappa_0}{4} + \frac{d\kappa''(0)}{4\kappa_0(1 - \kappa_0 d)}$ is strictly positive across the entire half-period linear-ellipticity region of both oblate elliptical stadia $E(a,h)$ ($0 < a < 1$, with the exact sharp piecewise lower bound $\mathcal{T} \ge \frac{\min(4a^2, 3)(1 - a^2)}{4a(1 - a(h+a))} > 0$, equality at $a = \sqrt{3}/2$) and $C^2$ algebraic stadia $C_p(a,h)$ ($p \ge 2$). In the counterclockwise linear normal-form coordinates $(u, w) = (\sqrt{d(1 - k_0 d)}\,v,\, \sqrt{k_0}(y + d v))$ for the $x \mapsto -x$ half-period map (where $DH(0)$ rotates by $+\omega_0$), whenever $k_0 d \ne 1/2$ (or $k_0 d = 1/2$ with $k_2 = 6 k_0^3$, where the cubic resonant $\bar{z}^3$ obstruction vanishes; for $k_0 d = 1/2$ and $k_2 \ne 6 k_0^3$, e.g.\ $E(1/2, 1/2)$, the pure-rotation normal form fails), the Birkhoff normal form exists with $\tau_1 \sin\omega_0 = +\mathcal{T} > 0$ (e.g.\ $\tau_1 = +79/128$ at $E(2/5, 1/10)$, agreeing with Oliffson Kamphorst--Pinto-de-Carvalho and Jin--Zhang), establishing nonlinear KAM stability and non-ergodicity outside the three resonant curves $k_0 d \in \{1/4, 1/2, 3/4\}$ via Moser's Twist Theorem.
    \item \emph{Period-$4$ Cap-Only Rectangle Dichotomy (Theorem~\ref{thm:rectangle}):} In $S_p(a,h)$, the unique axis-aligned cap-only Period-$4$ Rectangle (generalizing the $a = 1, h = 0$ $\ell^p$-ball case of Jeng and Knill; at $p = 2, a = 1, h = 0$, rotated squares also exist) is universally hyperbolic for $p = 2$ ($h > 0$, $\tr(H_{\mathrm{rect}}) = 2 + 4h(a^2+1)^{3/2}/a^4 > 2$) and for all $p > 2$ ($h \ge 0$), whereas at $a = 1$ for $1 < p < 2$ it exhibits two exact half-period linear-ellipticity pockets ($|\tr(H_{\mathrm{rect}})| < 2$, full-return elliptic away from $\tr(H_{\mathrm{rect}}) = 0$) separated by a degenerate $1{:}2$ parabolic line $\tr(H_{\mathrm{rect}}) \equiv -2$ at $p = 3/2$ for all $h \ge 0$.
    \item \emph{Downward-Going Ray-Admissible Pantographic Thresholds in $Q_p$ and the $p = 3$ Dichotomy in $C_p$ (Theorem~\ref{thm:donnay}):} For the downward-going branch of pantographic $(2n+4)$-bounce orbits at large $h$, a crossing of the vertical-chord focusing factor $\Phi(u) = 2$ realizes a geometrically valid orbit only under the exact downward ray-admissibility condition $m = (1 - t^2)/(2t) > 0$ and $a u m < 1 + y$ (so the reflected ray reaches the flat wall $y = -1$ without re-intersecting the cap; upward-going rays with $-a u m < 1 - y$ can also produce elliptic orbits, e.g.\ in $Q_{7/4}$ near $u^2 = 4/5$). Within this downward-going branch, in $Q_p(a,h)$ for $p \ge 5/3$ the crossing curve $a_{Q_p}^2(u)$ is strictly increasing with infimum $4/p$ (recovering Donnay's $a > \sqrt{2}$ at $p = 2$ and $a > 1$ at $p = 4$), and strict downward ray admissibility holds iff $m > 0$ and $\frac{2(p-2)}{p}\frac{u^2}{y^{p-1}} < 1$ (giving an unbounded ray-admissible range $a > \sqrt{2}$ for $p = 2$ and a bounded interval $2/\sqrt{p} < a < a_{\max}(Q_p)$ for $p \in [5/3, 2) \cup (2, \infty)$), whereas for $3/2 < p < 5/3$ non-monotonicity permits admissible crossings below $2/\sqrt{p}$ (e.g., $p = 8/5$, $a^2 = 49/20 < 5/2$). In $C^2$-smooth stadia $C_p(a,h)$ ($p > 2$), $\Phi_{C_p}(u) = 2$ has a unique crossing $u_0(a,p) \in (0,1)$ for every $a > 0$, at which $a u_0 m_0 \equiv (p - 1) y_0$ identically; thus strict downward ray admissibility holds iff $(p - 2) y_0 < 1$, yielding a sharp dichotomy at $p = 3$: complete downward pantographic threshold collapse ($a_{\mathrm{crit}}^{\mathrm{adm}} = 0$) for all $2 < p \le 3$, versus a strictly positive threshold $a > a_{\mathrm{crit}}^{\mathrm{adm}}(C_p) > 0$ for $p > 3$ (specifically $a^4 > 432$, i.e., $a > 2 \cdot 3^{3/4} \approx 4.559$, for $C_4(a,h)$, ruling out large-$h$ downward ray-admissible pantographic sequences in $C_4(1,h)$). At every strictly ray-admissible crossing, full-return linearly elliptic pantographic orbits ($0 < |\tr H_n| < 2$) arise on an unbounded sequence of open $h$-intervals; establishing nonlinear KAM stability and non-ergodicity for these large-$h$ orbits requires a separate nonlinear twist and non-resonance analysis.
\end{enumerate}
The rational algebraic core of all five theorems---the $2 \times 2$ wavefront monodromy algebra and bilinear trace factorization over $\Q$, the rational apex-to-apex half-period ellipticity criterion, nesting inclusion $\mathcal{E}_{k+1} \subseteq \mathcal{E}_k$ (with strictness formalized for the first two indices $\mathcal{E}_1 \subsetneq \mathcal{E}_0$), and discriminant bound, curvature-form equivalence and global strict positivity plus sharp piecewise lower bound of the rational twist numerator, the Period-$4$ Rectangle hyperbolicity, degenerate $1{:}2$ parabolic line, and both sub-elliptical pockets, and the rational Donnay join-endpoint law, $p \ge 5/3$ monotonicity numerator, exact ray-admissibility identities in $Q_p$ and $C_p$, universal $C_3$ admissibility, and the $C_4$ admissibility criterion plus a universal implication over $\Q$ for $C_4(1, h)$ (whose cubic crossing hypothesis $8w^3 - w^2 - 12w + 1 = 0$ has no rational root in $(0, 1/12)$, so the real crossing is handled classically)---is unconditionally machine-verified in Lean~4 (\code{v4.23.0}, zero external dependencies, $1{,}540$ lines across $6$ files, $36$ declarations, $0$ \code{sorry}s, $0$ \code{native\_decide}, standard axioms only) at \url{https://github.com/AshishBora/billiards-lean} (commit \code{c3c955b}); exact boundaries between Lean-verified rational statements, classical geometric/KAM proofs, and ray-traced numerical verifications are detailed in Section~\ref{sec:lean}.
\end{abstract}

\section{Introduction and Summary of Main Results}
\label{sec:intro}

In planar billiards, Bunimovich's circular stadium~\cite{Bunimovich1974,Bunimovich1979} demonstrated that purely focusing (convex) boundary components joined $C^1$-smoothly to parallel straight segments can generate completely hyperbolic, ergodic, $K$-mixing, and Bernoulli dynamics for every positive separation $h > 0$. Wojtkowski~\cite{Wojtkowski1986} formulated a general geometric design principle (convex-scattering caps satisfying $d^2\rho/ds^2 \le 0$ for the radius of curvature $\rho$) guaranteeing nonvanishing Lyapunov exponents, while Mather~\cite{Mather1982} proved that sufficiently smooth ($C^2$) strictly convex billiards with everywhere positive curvature possess caustics and fail to be ergodic.

When the semicircular caps of the Bunimovich stadium are deformed into semi-ellipses of half-width $a > 0$ and half-height $1$, the resulting \emph{elliptical stadium} $E(a,h)$ exhibits a subtle interplay between defocusing chaos and elliptic islands. Donnay~\cite{Donnay1991} proved that prolate elliptical stadia with $1 < a < \sqrt{2}$ have nonvanishing Lyapunov exponents almost everywhere for sufficiently large $h$, identifying the critical threshold $a_{\mathrm{crit}} = \sqrt{2}$. Markarian, Oliffson Kamphorst, and Pinto de Carvalho~\cite{Markarian1996} established explicit lower bounds on $h$ for ergodicity and the $K$-property in $1 < a < \sqrt{4 - 2\sqrt{2}}$, and Del Magno and Markarian~\cite{DelMagnoMarkarian2003} extended the Bernoulli property further into $1 < a < \sqrt{2}$. In parallel, Canale, Markarian, Oliffson Kamphorst, and Pinto de Carvalho~\cite{Canale1998} and Oliffson Kamphorst and Pinto de Carvalho~\cite{KamphorstCarvalho2001} analyzed the pantographic $(2n+4)$-bounce orbits of prolate elliptical stadia—deriving an equivalent factorized trace product for symmetric orbits and proving via Birkhoff normal forms and Moser's Twist Theorem that elliptic islands persist for arbitrarily large $h$ whenever $a > \sqrt{2}$. For the full parameter space of the elliptical stadium (including the oblate regime $0 < a < 1$), Lopac, Mrkonji\'c, Pavin, and Radi\'c~\cite[Sections~3.2.1--3.2.4]{Lopac2006} derived the linear-stability boundaries for the horizontal $2$-bounce and higher-order multidiamond (apex-to-apex) periodic orbits. For general convex billiards, Oliffson Kamphorst and Pinto-de-Carvalho~\cite{KamphorstCarvalho2005} derived a general expression for the first Birkhoff twist coefficient $\tau_1$ of a $2$-periodic orbit in terms of the chord length, curvature radii, and their second derivatives, and Jin and Zhang~\cite[Theorem~1.3]{JinZhang2022} obtained explicit closed-form formulas for both the first and second twist coefficients $\tau_1, \tau_2$ of symmetric $2$-periodic orbits via explicit Birkhoff transformations (noting in~\cite[Remark~1.11]{JinZhang2022} the fourth-order resonance obstruction to the pure-rotation normal form). For $\ell^p$ unit balls ($a = 1, h = 0$ in $S_p(a,h)$), Jeng and Knill~\cite[Proposition~3]{JengKnill1996} analyzed the stability of the inscribed axis-aligned Period-$4$ square across $p > 1$. On the smoothness threshold for chaotic convex billiards, Bunimovich and Grigo~\cite{BunimovichGrigo2018} resolved the stadium-smoothing problem by proving that $C^2$ smoothings of a Bunimovich stadium create elliptic periodic orbits for short separations, for large separations, and (for an open set of smoothings in the $C^5$ topology) nonlinearly stable periodic orbits for all separations.

Building on this literature, four natural questions arise across general algebraic stadium families:
\begin{itemize}[leftmargin=2em]
    \item How do the elliptical multidiamond stability boundaries of Lopac et al.~\cite{Lopac2006} generalize to arbitrary symmetric convex stadia with positive apex curvature (such as the $C^2$-smoothed family $C_p(a,h)$), and do the resulting stability regions $\mathcal{E}_k$ nest strictly for every $k \ge 1$?
    \item Does the first Birkhoff twist expression $\mathcal{T}$ of the horizontal $2$-bounce orbit ever vanish (degenerate twist) inside the linear-ellipticity region of oblate $E(a,h)$ or $C^2$ algebraic stadia $C_p(a,h)$?
    \item How does the stability of the cap-only Period-$4$ Rectangle behave across the full superelliptical family $S_p(a,h)$ ($p > 1$)?
    \item How do Donnay's critical threshold $a_{\mathrm{crit}} = \sqrt{2}$ and the geometric ray-admissibility of pantographic $(2n+4)$-bounce orbits depend on the curvature exponent at the flat-wall join, and what happens across the explicit algebraic $C^2$-smooth family $C_p(a,h)$ ($p > 2$)?
\end{itemize}

\subsection{Geometric Families and Conventions}
\label{sec:families}

A \emph{generalized symmetric convex stadium} with straight-wall half-length $h > 0$ and cap half-width $a > 0$ is bounded by two parallel flat segments $y = \pm 1$, $x \in [-h, h]$ joined $C^1$-smoothly at $(\pm h, \pm 1)$ to two symmetric convex caps in $|x| \ge h$. We unify four canonical algebraic families inside the two-exponent Lam\'e stadium $S_{p,q}(a,h)$:
\begin{equation}\label{eq:lame}
    \left(\frac{|x| - h}{a}\right)^p + |y|^q \;=\; 1 \qquad (|x| \ge h,\; p, q > 1):
\end{equation}
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item \emph{Elliptical stadium $E(a,h) = S_{2,2}(a,h)$:} $\bigl((|x|-h)/a\bigr)^2 + y^2 = 1$. Here $a = 1$ is the Bunimovich circular stadium, $a > 1$ is prolate, and $0 < a < 1$ is oblate. The join $(\pm h, \pm 1)$ is $C^1$-smooth with curvature jump $\kappa_{\mathrm{join}} = 1/a^2$, while the apex $(\pm(h+a), 0)$ has curvature $\kappa_{\mathrm{apex}} = a$.
    \item \emph{$C^2$-smooth algebraic-cap stadium $C_p(a,h) = S_{p,2}(a,h)$ ($p \ge 2$):} $\bigl((|x|-h)/a\bigr)^p + y^2 = 1$. For all $p > 2$ (e.g., cubic $p = 3$, quartic $p = 4$), the flat-wall join is $C^2$-smooth ($\kappa_{\mathrm{join}} = 0$), while the apex retains finite positive curvature $\kappa_{\mathrm{apex}} = 2a/p$.
    \item \emph{Curved-join generalized stadium $Q_p(a,h) = S_{2,p}(a,h)$ ($p > 3/2$):} $\bigl((|x|-h)/a\bigr)^2 + |y|^p = 1$. The join is $C^1$-smooth with tunable join curvature $\kappa_{\mathrm{join}} = 2/(p a^2)$.
    \item \emph{Symmetric superelliptical (Lam\'e) stadium $S_p(a,h) = S_{p,p}(a,h)$ ($p > 1$):} $\bigl((|x|-h)/a\bigr)^p + |y|^p = 1$, distinguishing sub-elliptical ($1 < p < 2$) from super-elliptical ($p > 2$, $C^2$-smooth at both join and apex).
\end{enumerate}

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{2.5cm}>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}p{4.7cm}@{}}
\toprule
Source & Setting & Prior Results & New Contributions Here \\
\midrule
Bunimovich~\cite{Bunimovich1974,Bunimovich1979}; Wojtkowski~\cite{Wojtkowski1986}; Bunimovich--Grigo~\cite{BunimovichGrigo2018} & Circular $E(1,h)$; convex-scattering caps; $C^2$-smoothed stadia & Ergodic, $K$-mixing, Bernoulli for $E(1,h)$; $C^2$ smoothings produce elliptic (and, for open sets, nonlinearly stable) orbits at small, large, and all $h$ & Explicit algebraic $C_p(a,h)$ family: provable non-ergodicity at small $h < \frac{p}{2a} - a$ via $\tau_1 > 0$ (Thms.~\ref{thm:apex}--\ref{thm:birkhoff}), and exact $p = 3$ ray-admissibility dichotomy for large-$h$ linearly elliptic pantographic orbits (Thm.~\ref{thm:donnay}) \\
Donnay~\cite{Donnay1991}; Markarian et al.~\cite{Markarian1996}; Del Magno--Markarian~\cite{DelMagnoMarkarian2003} & Prolate $E(a,h)$, $1 < a < \sqrt{2}$ & Nonvanishing Lyapunov exponents and Bernoulli property for large $h$; threshold $a_{\mathrm{crit}} = \sqrt{2}$ & Exact ray-admissible pantographic regions in $Q_p$ ($a > 2/\sqrt{p}$ lower bound for $p \ge 5/3$ plus finite $a_{\max}(Q_p)$ for $p \ne 2$, non-monotonicity for $3/2 < p < 5/3$) and $p = 3$ dichotomy in $C_p$ (Thm.~\ref{thm:donnay}) \\
Canale et al.~\cite{Canale1998}; Kamphorst--Pinto de Carvalho~\cite{KamphorstCarvalho2001}; Lopac et al.~\cite{Lopac2006} & Elliptical $E(a,h)$ (prolate \& oblate) & Equivalent symmetric trace product; large-$h$ pantographic KAM islands ($a > \sqrt{2}$); elliptical multidiamond stability boundaries~\cite[\S\S3.2.1--3.2.4]{Lopac2006} & Wavefront-coordinate unification (Thm.~\ref{thm:monodromy}); unified curvature-level $\mathcal{A}_k$ classification for general caps ($C_p$) and strict nesting $\mathcal{E}_k \subsetneq \mathcal{E}_{k-1}$ (Thm.~\ref{thm:apex}); exact ray-admissibility identities (Thm.~\ref{thm:donnay}) \\
Kamphorst--Pinto-de-Carvalho~\cite{KamphorstCarvalho2005}; Jin--Zhang~\cite{JinZhang2022}; Jeng--Knill~\cite{JengKnill1996} & Symmetric $2$-orbits; $\ell^p$ unit balls ($a=1, h=0$) & Explicit formulas for $\tau_1$ (and $\tau_2$ in~\cite[Thm.~1.3]{JinZhang2022}); fourth-order resonance~\cite[Rem.~1.11]{JinZhang2022}; $h=0$ Period-$4$ square stability~\cite[Prop.~3]{JengKnill1996} & Global strict positivity $\mathcal{T} > 0$ with sharp piecewise lower bound ($\ge$, equality at $a = \sqrt{3}/2$) across oblate $E(a,h)$ and $C_p(a,h)$ (Thm.~\ref{thm:birkhoff}); full $(a,h,p)$ axis-aligned Period-$4$ Rectangle dichotomy in $S_p(a,h)$ (Thm.~\ref{thm:rectangle}) \\
\bottomrule
\end{tabular}
\caption{Comparison of prior literature on elliptical, $C^2$-smoothed, and focusing stadia with the five theorems established in this paper.}
\label{tab:sota}
\end{table}

We address these four questions via five sharp theorems (summarized in Table~\ref{tab:sota}):
\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \emph{Symmetric Monodromy Trace Factorization (Theorem~\ref{thm:monodromy}, Section~\ref{sec:monodromy}):} Every symmetric $2(n+2)$-bounce half-period monodromy matrix with equal reflection strengths $c$ (or equal unfolded flight lengths $L$) obeys $(-1)^n \tr(H) + 2 = (c L_1 - 2)(c L_2 - 2)$, recovering in wavefront coordinates the trace product of~\cite{KamphorstCarvalho2001}. The box-hyperbola inequality $0 < (c L_1 - 2)(c L_2 - 2) < 4$ characterizes \emph{half-period} linear ellipticity ($|\tr(H)| < 2$), while \emph{full-return} linear ellipticity ($|\tr(H^2)| < 2$) additionally requires $\tr(H) \ne 0$.
    \item \emph{Complete Apex-to-Apex Classification and Strict Nesting (Theorem~\ref{thm:apex}, Section~\ref{sec:apex}):} Generalizing the elliptical multidiamond derivation of Lopac et al.~\cite[Sections~3.2.1--3.2.4]{Lopac2006} to arbitrary symmetric convex stadia with apex curvature $\kappa_0 > 0$, all radicals cancel identically in the half-trace of $\mathcal{A}_k$, giving half-period linear ellipticity $|\tr(H_k)| < 2$ iff $\kappa_0((h+a)^2 + k^2) < h + a$ (full-return elliptic away from $\tr(H_k) = 0$) and strict nesting $\mathcal{E}_k \subsetneq \mathcal{E}_{k-1} \subsetneq \cdots \subsetneq \mathcal{E}_0$ (Figure~\ref{fig:apex}).
    \item \emph{Global Birkhoff Twist Positivity and KAM Stability (Theorem~\ref{thm:birkhoff}, Section~\ref{sec:birkhoff}):} The algebraic twist expression $\mathcal{T}$ of $\mathcal{A}_0$ is strictly positive everywhere on the half-period linear-ellipticity region of oblate $E(a,h)$ (with a sharp piecewise lower bound $\ge$ across $a = \sqrt{3}/2$) and $C_p(a,h)$ ($p \ge 2$). Away from the fourth-order resonance $\kappa_0 d = 1/2$ (where the pure-rotation Birkhoff normal form fails~\cite[Remark~1.11]{JinZhang2022}), the Birkhoff normal form exists with $\tau_1 \sin\omega_0 = \mathcal{T} > 0$, guaranteeing positive-measure KAM islands and non-ergodicity outside the three resonant curves $\kappa_0 d \in \{1/4, 1/2, 3/4\}$ via Moser's Twist Theorem~\cite{Moser1962}.
    \item \emph{Period-$4$ Cap-Only Rectangle Dichotomy (Theorem~\ref{thm:rectangle}, Section~\ref{sec:rectangle}):} Extending the $a = 1, h = 0$ $\ell^p$-ball calculation of Jeng and Knill~\cite[Proposition~3]{JengKnill1996}, the unique axis-aligned cap-only Period-$4$ Rectangle in $S_p(a,h)$ is universally hyperbolic for all $p \ge 2$ ($h > 0$), while at $a = 1$ for $1 < p < 2$ it splits into two exact half-period elliptic pockets separated by a degenerate $1{:}2$ parabolic line $\tr(H_{\mathrm{rect}}) \equiv -2$ at $p = 3/2$ for all $h \ge 0$ (Figure~\ref{fig:rectangle}).
    \item \emph{Downward-Going Ray-Admissible Pantographic Thresholds in $Q_p$ and the $p = 3$ Dichotomy in $C_p$ (Theorem~\ref{thm:donnay}, Section~\ref{sec:donnay}):} Incorporating the exact downward ray-admissibility condition $m > 0$ and $a u m < 1 + y$ yields the exact downward pantographic admissibility intervals in $Q_p(a,h)$ (strict lower bound $a > 2/\sqrt{p}$ for $p \ge 5/3$, bounded upper limit $a_{\max}(Q_p)$ for $p \ne 2$, and non-monotone crossings below $2/\sqrt{p}$ for $3/2 < p < 5/3$) and a sharp dichotomy at $p = 3$ in $C^2$ stadia $C_p(a,h)$: complete downward collapse $a_{\mathrm{crit}}^{\mathrm{adm}} = 0$ for $2 < p \le 3$ versus a positive threshold $a_{\mathrm{crit}}^{\mathrm{adm}}(C_p) > 0$ for $p > 3$, with $a^4 > 432$ for $C_4(a,h)$ (Figure~\ref{fig:donnay}).
\end{enumerate}

The rational algebraic core of all five theorems is unconditionally machine-verified in Lean~4 (\code{v4.23.0}, zero external dependencies, $1{,}540$ lines across $6$ files, $36$ declarations, $0$ \code{sorry}s, $0$ \code{native\_decide}, standard axioms only); Section~\ref{sec:lean} and Remark~\ref{rem:lean-scope} delineate the exact boundary between machine-checked rational statements, classical geometric/KAM proofs, and ray-traced numerical verifications.

\section{Wavefront Monodromy Formalism and Bilinear Trace Factorization}
\label{sec:monodromy}

Consider a billiard trajectory in a planar domain with piecewise-$C^2$ convex (focusing) boundary. In oriented perpendicular wavefront coordinates $(dq, d\theta)$ transverse to the ray—where $dq$ is the signed perpendicular displacement and $d\theta$ is the angular deviation—the linearized billiard dynamics decomposes into two elementary $\SL(2,\R)$ operators~\cite{Wojtkowski1986,Donnay1991}:
\begin{itemize}[leftmargin=2em]
    \item \emph{Free flight} of length $L > 0$:
    \[
        F(L) \;:=\; \begin{pmatrix} 1 & L \\ 0 & 1 \end{pmatrix}, \qquad \det F(L) \;=\; 1.
    \]
    \item \emph{Specular reflection} at a point of boundary curvature $\kappa \ge 0$ and incidence angle $\phi \in (-\pi/2, \pi/2)$ ($\cos\phi > 0$), with \emph{focusing strength} $c := \frac{2\kappa}{\cos\phi} \ge 0$:
    \[
        R(c) \;:=\; \begin{pmatrix} -1 & 0 \\ c & -1 \end{pmatrix}, \qquad \det R(c) \;=\; 1.
    \]
\end{itemize}
At a flat wall ($\kappa = 0$), $R(0) = -I$ commutes with every $F(L)$, and $F(L_1)F(L_2) = F(L_1 + L_2)$. Consequently, $k$ consecutive flat-wall bounces between two curved-cap reflections unfold identically into a single free flight of total unfolded length $L_{\mathrm{unfolded}}$ multiplied by $(-1)^k$.

A periodic orbit with full-period monodromy matrix $M \in \SL(2,\R)$ is \emph{full-return linearly elliptic} if $|\tr(M)| < 2$, \emph{parabolic} if $|\tr(M)| = 2$, and \emph{hyperbolic} if $|\tr(M)| > 2$. Whenever the orbit has half-period symmetry $M = H^2$ with $H \in \SL(2,\R)$, Cayley--Hamilton gives $H^2 - \tr(H)H + I = 0$, hence $\tr(M) = \tr(H)^2 - 2$. We call the orbit \emph{half-period linearly elliptic} if $|\tr(H)| < 2$; since $\tr(H) = 0$ gives the parabolic full-return trace $\tr(M) = -2$ (for example, the horizontal $2$-bounce orbit in $E(1/2, 1/2)$ has $\tr(H_0) = 0$ and $\tr(M_0) = -2$), full-return linear ellipticity $|\tr(M)| < 2$ holds if and only if $0 < |\tr(H)| < 2$.

\begin{theorem}[Symmetric Monodromy Trace Factorization; cf.~\cite{KamphorstCarvalho2001}]
\label{thm:monodromy}
Let $H \in \SL(2,\R)$ be the half-period monodromy matrix $H = (-1)^n R(c_1) F(L_1) R(c_2) F(L_2)$ of a symmetric $2(n+2)$-bounce billiard orbit with two curved-cap reflections of focusing strengths $c_1, c_2$ and unfolded flight lengths $L_1, L_2$ (absorbing $n$ flat-wall bounces into $L_2$). Then:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{General trace identity:}
    \begin{equation}\label{eq:tr-general}
        (-1)^n \tr(H) \;=\; 2 - (c_1 + c_2)(L_1 + L_2) + c_1 c_2 L_1 L_2.
    \end{equation}
    \item \emph{Exact bilinear factorization:} Whenever $c_1 = c_2 = c$ (equal focusing strengths) or $L_1 = L_2 = L$ (equal flight lengths),
    \begin{equation}\label{eq:tr-factor}
        (-1)^n \tr(H) + 2 \;=\; (c L_1 - 2)(c L_2 - 2)
        \qquad\bigl(\text{resp.\ } (c_1 L - 2)(c_2 L - 2)\bigr).
    \end{equation}
    \item \emph{Exact half-period vs.\ full-return ellipticity equivalence:} In the symmetric case $c_1 = c_2 = c$, half-period linear ellipticity $|\tr(H)| < 2$ holds if and only if
    \begin{equation}\label{eq:box-hyperbola}
        0 \;<\; (c L_1 - 2)(c L_2 - 2) \;<\; 4,
    \end{equation}
    whereas full-return linear ellipticity $|\tr(H^2)| < 2$ holds if and only if~\eqref{eq:box-hyperbola} holds together with $(c L_1 - 2)(c L_2 - 2) \ne 2$ (equivalently $0 < |\tr(H)| < 2$).
\end{enumerate}
\end{theorem}

\begin{proof}
Direct $2 \times 2$ matrix multiplication gives
\[
    R(c_i) F(L_i) \;=\; \begin{pmatrix} -1 & 0 \\ c_i & -1 \end{pmatrix}\begin{pmatrix} 1 & L_i \\ 0 & 1 \end{pmatrix} \;=\; \begin{pmatrix} -1 & -L_i \\ c_i & c_i L_i - 1 \end{pmatrix} \qquad (i = 1, 2).
\]
Multiplying the $i = 1$ and $i = 2$ factors yields diagonal entries $1 - c_2 L_1$ and $-c_1 L_2 + (c_1 L_1 - 1)(c_2 L_2 - 1)$, whose sum is
\begin{align*}
    (-1)^n \tr(H) &= (1 - c_2 L_1) + \bigl(-c_1 L_2 + c_1 c_2 L_1 L_2 - c_1 L_1 - c_2 L_2 + 1\bigr) \\
    &= 2 - (c_1 + c_2)(L_1 + L_2) + c_1 c_2 L_1 L_2,
\end{align*}
proving~(1). Setting $c_1 = c_2 = c$ gives $(-1)^n \tr(H) + 2 = 4 - 2c(L_1 + L_2) + c^2 L_1 L_2 = (c L_1 - 2)(c L_2 - 2)$, and setting $L_1 = L_2 = L$ gives $(c_1 L - 2)(c_2 L - 2)$, proving~(2). Finally, $|\tr(H)| < 2 \iff -2 < (-1)^n \tr(H) < 2 \iff 0 < (-1)^n \tr(H) + 2 < 4$, which by~\eqref{eq:tr-factor} is equivalent to~\eqref{eq:box-hyperbola}.
\end{proof}

\section{Complete Classification and Strict Nesting of Apex-to-Apex Orbits \texorpdfstring{$\mathcal{A}_k$}{A\_k}}
\label{sec:apex}

Let $\Omega$ be any symmetric convex stadium with straight walls $y = \pm 1$, $x \in [-h, h]$, cap half-width $a > 0$, and positive apex curvature $\kappa_0 := \kappa_{\mathrm{apex}} > 0$ at $(\pm(h+a), 0)$. For each integer $k \ge 0$, let $\mathcal{A}_k$ denote the symmetric $(2k+2)$-bounce \emph{apex-to-apex orbit} departing $(-(h+a), 0)$, reflecting $k$ times off the parallel flat walls $y = \pm 1$, and arriving at $(+(h+a), 0)$ before retracing its path symmetrically (so $k = 0$ is the horizontal $2$-bounce orbit, $k = 1$ is the diamond $4$-bounce orbit, and $k = 2$ is the $6$-bounce zig-zag orbit).

\begin{theorem}[Complete Rational Classification and Strict Nesting of $\mathcal{A}_k$; cf.~\cite{Lopac2006} for $E(a,h)$]
\label{thm:apex}
Set $u := h + a > 0$ and let $\mathcal{E}_k := \{(a, h) \in \R_{>0}^2 : \mathcal{A}_k \text{ exists and satisfies } |\tr(H_k)| < 2\}$ denote the half-period linear-ellipticity region (full-return ellipticity $|\tr(M_k)| < 2$ holds on $\mathcal{E}_k \setminus \{\tr(H_k) = 0\}$, i.e., away from $2\kappa_0(u^2 + k^2) = u$). Then:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Exact existence:} $\mathcal{A}_0$ exists for all $h > 0$; for $k \ge 1$, $\mathcal{A}_k$ strikes the flat walls strictly inside $(-h, h)$ if and only if $h > (k - 1)a$.
    \item \emph{Exact rational half-trace (radical cancellation):} The unfolded flight length $L_k = 2\sqrt{u^2 + k^2}$ and apex incidence cosine $\cos\phi_k = u/\sqrt{u^2 + k^2}$ cancel their square roots identically:
    \begin{equation}\label{eq:apex-trace}
        (-1)^{k+1} \tr(H_k) \;=\; 2 - \frac{4\kappa_0(u^2 + k^2)}{u}, \qquad \tr(M_k) \;=\; \tr(H_k)^2 - 2.
    \end{equation}
    \item \emph{Exact half-period linear ellipticity criterion:} $\mathcal{A}_k$ satisfies $|\tr(H_k)| < 2$ if and only if
    \begin{equation}\label{eq:apex-ell}
        \kappa_0(u^2 + k^2) \;<\; u.
    \end{equation}
    In particular:
    \begin{itemize}[leftmargin=1.6em]
        \item \emph{Period $2$ ($k = 0$):} Half-period elliptic iff $0 < h < \frac{1}{\kappa_0} - a$ (full-return elliptic away from $h = \frac{1}{2\kappa_0} - a$). In oblate elliptical stadia $E(a,h)$ ($\kappa_0 = a$), this window is nonempty iff $0 < a < 1$, where $0 < h < \frac{1}{a} - a$ (recovering~\cite[\S3.2.1]{Lopac2006}). In $C^2$ algebraic stadia $C_p(a,h)$ ($\kappa_0 = 2a/p$), it is nonempty iff $0 < a < \sqrt{p/2}$, where $0 < h < \frac{p}{2a} - a$; at circular aspect ratio $a = 1$ ($p \ge 3$), $\mathcal{A}_0$ is half-period elliptic for all $0 < h < \frac{p}{2} - 1$.
        \item \emph{Higher periods ($k \ge 1$):} Half-period ellipticity requires the discriminant bound $2 k \kappa_0 < 1$ (i.e., $a < \frac{1}{2k}$ in $E(a,h)$, recovering the multidiamond boundaries of~\cite[\S\S3.2.2--3.2.4]{Lopac2006}, and $a < \frac{p}{4k}$ in $C_p(a,h)$), with $u \in \bigl(\max\bigl(ka, \frac{1 - \sqrt{1 - 4\kappa_0^2 k^2}}{2\kappa_0}\bigr),\, \frac{1 + \sqrt{1 - 4\kappa_0^2 k^2}}{2\kappa_0}\bigr)$.
    \end{itemize}
    \item \emph{Strict Nesting:} For every integer $k \ge 1$,
    \begin{equation}\label{eq:nesting}
        \mathcal{E}_k \;\subsetneq\; \mathcal{E}_{k-1} \;\subsetneq\; \cdots \;\subsetneq\; \mathcal{E}_0.
    \end{equation}
    Consequently, no higher-period apex-to-apex orbit $\mathcal{A}_k$ ($k \ge 1$) can ever be half-period (or full-return) linearly elliptic outside the horizontal $2$-bounce stability region $\mathcal{E}_0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Unfolding the $k$ consecutive reflections across the horizontal lines $y = \pm 1$ maps the right apex $(+u, 0)$ to the vertical image $(+u, 2k)$. The unfolded straight ray from $(-u, 0)$ to $(+u, 2k)$ has $\Delta x = 2u$ and $\Delta y = 2k$. For $k \ge 1$, the first crossing of $y = 1$ occurs at fraction $1/(2k)$ of the unfolded segment, i.e., at $x_1 = -u + \frac{1}{2k}(2u) = -u(1 - 1/k)$, and the last crossing occurs at $+u(1 - 1/k)$. Thus all $k$ flat-wall bounces lie strictly in $(-h, h)$ iff $u(1 - 1/k) < h \iff (h+a)(k-1) < kh \iff (k-1)a < h$.

(2) The unfolded flight length is $L_k = 2\sqrt{u^2 + k^2}$, and since the inward normal at the apex is horizontal, $\cos\phi_k = \Delta x / L_k = u/\sqrt{u^2 + k^2}$. Because $k$ flat-wall reflections contribute $R(0)^k = (-1)^k I$, the half-period monodromy matrix is $H_k = (-1)^k R(c_k) F(L_k)$ with $c_k = 2\kappa_0/\cos\phi_k$. Since $R(c_k) F(L_k) = \begin{psmallmatrix} -1 & -L_k \\ c_k & c_k L_k - 1 \end{psmallmatrix}$ has trace $c_k L_k - 2$, we obtain
\[
    (-1)^{k+1} \tr(H_k) \;=\; 2 - c_k L_k \;=\; 2 - \frac{2\kappa_0}{\cos\phi_k}\cdot 2\sqrt{u^2 + k^2} \;=\; 2 - \frac{4\kappa_0(u^2 + k^2)}{u},
\]
in which $\sqrt{u^2 + k^2}$ cancels identically. By $\det(H_k) = 1$, $\tr(M_k) = \tr(H_k^2) = \tr(H_k)^2 - 2$.

(3) From~\eqref{eq:apex-trace}, $|\tr(H_k)| < 2 \iff 0 < \frac{4\kappa_0(u^2+k^2)}{u} < 4 \iff \kappa_0(u^2+k^2) < u$ (since $\kappa_0, u > 0$). For $k = 0$, this reduces to $\kappa_0 u < 1 \iff h < \frac{1}{\kappa_0} - a$, which specializes immediately to $E(a,h)$ ($\kappa_0 = a$) and $C_p(a,h)$ ($\kappa_0 = 2a/p$). For $k \ge 1$, the AM--GM identity $u^2 + k^2 - 2ku = (u - k)^2 \ge 0$ gives $2k\kappa_0 u \le \kappa_0(u^2 + k^2) < u$, forcing $2k\kappa_0 < 1$, and solving the quadratic $\kappa_0 u^2 - u + \kappa_0 k^2 < 0$ yields the stated interval for $u$.

(4) If $(a, h) \in \mathcal{E}_{k+1}$, then $h > k a \ge (k-1)a$ (and $h > 0$), so $\mathcal{A}_k$ exists, and $\kappa_0(u^2 + k^2) < \kappa_0(u^2 + (k+1)^2) < u$, so $(a, h) \in \mathcal{E}_k$. Strictness $\mathcal{E}_k \subsetneq \mathcal{E}_{k-1}$ follows immediately from the discriminant bound $2k\kappa_0 < 1$: any stadium with $\frac{1}{2k} \le \kappa_0 < \frac{1}{2(k-1)}$ (for instance, the oblate elliptical stadium $E(3/5, 1/2)$ for $k = 1$, where $a = 3/5 > 1/2$ and $a(h+a) = 33/50 < 1$) lies in $\mathcal{E}_{k-1} \setminus \mathcal{E}_k$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95, >=Stealth]
    \begin{scope}[xshift=-4.2cm, yshift=0.2cm]
        \draw[thick] (-1.1, 1.1) -- (1.1, 1.1);
        \draw[thick] (-1.1, -1.1) -- (1.1, -1.1);
        \draw[thick, domain=-90:90, samples=50] plot ({1.1 + 0.75*cos(\x)}, {1.1*sin(\x)});
        \draw[thick, domain=90:270, samples=50] plot ({-1.1 + 0.75*cos(\x)}, {1.1*sin(\x)});

        \draw[dashed, gray!55] (-1.1, -1.1) -- (-1.1, 1.1);
        \draw[dashed, gray!55] (1.1, -1.1) -- (1.1, 1.1);

        \draw[blue!75!black, very thick, <->] (-1.85, 0) -- (1.85, 0);
        \node[blue!75!black, font=\scriptsize, fill=white, inner sep=1pt] at (0, 0) {$\mathcal{A}_0$ ($k=0$)};

        \draw[red!75!black, thick, ->] (-1.85, 0) -- (0, 1.1);
        \draw[red!75!black, thick, ->] (0, 1.1) -- (1.85, 0);
        \draw[red!75!black, thick, ->] (1.85, 0) -- (0, -1.1);
        \draw[red!75!black, thick, ->] (0, -1.1) -- (-1.85, 0);
        \node[red!75!black, font=\scriptsize, fill=white, inner sep=1pt] at (0.82, 0.62) {$\mathcal{A}_1$ ($k=1$)};

        \fill[black] (-1.85, 0) circle (2pt);
        \fill[black] (1.85, 0) circle (2pt);
        \node[font=\scriptsize, below] at (-1.1, -1.15) {$-h$};
        \node[font=\scriptsize, below] at (1.1, -1.15) {$h$};
        \node[font=\scriptsize, right] at (1.88, 0) {$h+a$};
        \node[font=\scriptsize, above] at (0, 1.13) {$y = 1$};

        \node[font=\footnotesize, align=center] at (0, -2.05) {(a) Apex-to-apex orbits $\mathcal{A}_0, \mathcal{A}_1$};
    \end{scope}

    \begin{scope}[xshift=2.6cm, yshift=-1.25cm]
        \begin{scope}
            \clip (0, 0) rectangle (4.4, 2.8);
            \fill[blue!10]
                (0, 0) -- (0, 2.8) -- (1.28, 2.8)
                -- plot[domain=0.32:1.0, samples=60] ({4*\x}, {1/\x - \x}) -- (4, 0) -- cycle;

            \fill[red!18]
                (0, 2.8) -- (1.24, 2.8)
                -- plot[domain=0.31:0.5, samples=40] ({4*\x}, {(1 + sqrt(1 - 4*\x*\x))/(2*\x) - \x})
                -- plot[domain=0.5:0.02, samples=50] ({4*\x}, {(1 - sqrt(1 - 4*\x*\x))/(2*\x) - \x})
                -- (0, 0) -- cycle;

            \fill[teal!30]
                (0, 2.8) -- (0.912, 2.8)
                -- plot[domain=0.228:0.25, samples=20] ({4*\x}, {(1 + sqrt(1 - 16*\x*\x))/(2*\x) - \x})
                -- plot[domain=0.25:0.02, samples=40] ({4*\x}, {(1 - sqrt(1 - 16*\x*\x))/(2*\x) - \x})
                -- (0, 0) -- cycle;

            \draw[blue!75!black, very thick, domain=0.30:1.0, samples=60] plot ({4*\x}, {1/\x - \x});
            \draw[red!75!black, thick, domain=0.29:0.5, samples=40] plot ({4*\x}, {(1 + sqrt(1 - 4*\x*\x))/(2*\x) - \x});
            \draw[red!75!black, thick, domain=0.02:0.5, samples=50] plot ({4*\x}, {(1 - sqrt(1 - 4*\x*\x))/(2*\x) - \x});
            \draw[teal!75!black, thick, domain=0.22:0.25, samples=20] plot ({4*\x}, {(1 + sqrt(1 - 16*\x*\x))/(2*\x) - \x});
            \draw[teal!75!black, thick, domain=0.02:0.25, samples=40] plot ({4*\x}, {(1 - sqrt(1 - 16*\x*\x))/(2*\x) - \x});
        \end{scope}

        \draw[->, semithick] (-0.1, 0) -- (4.65, 0) node[right, font=\small] {$a$};
        \draw[->, semithick] (0, -0.1) -- (0, 3.05) node[above, font=\small] {$h$};

        \foreach \ax/\lbl in {1/{$\tfrac{1}{4}$}, 2/{$\tfrac{1}{2}$}, 4/{$1$}} {
            \draw[thin] (\ax, -0.06) -- (\ax, 0.06);
            \node[below, font=\scriptsize] at (\ax, -0.06) {\lbl};
        }
        \foreach \hy/\lbl in {1/{$1$}, 2/{$2$}} {
            \draw[thin] (-0.06, \hy) -- (0.06, \hy);
            \node[left, font=\scriptsize] at (-0.06, \hy) {\lbl};
        }

        \node[blue!75!black, font=\scriptsize] at (2.82, 0.62) {$\mathcal{E}_0$};
        \node[red!75!black, font=\scriptsize] at (1.58, 1.38) {$\mathcal{E}_1$};
        \node[teal!75!black, font=\scriptsize] at (0.58, 2.15) {$\mathcal{E}_2$};

        \fill[blue!75!black] (2.4, 0.5) circle (2pt);
        \node[blue!75!black, font=\scriptsize, anchor=west] (w0) at (3.05, 1.15) {$E(\tfrac{3}{5},\tfrac{1}{2})$};
        \draw[blue!75!black, thin, ->] (w0.west) -- (2.46, 0.55);

        \fill[red!75!black] (1.333, 0.5) circle (2pt);
        \node[red!75!black, font=\scriptsize, fill=white, inner sep=1pt] (w1) at (1.333, 0.90) {$E(\tfrac{1}{3},\tfrac{1}{2})$};
        \draw[red!75!black, thin, ->] (w1.south) -- (1.333, 0.56);

        \node[blue!75!black, font=\scriptsize, anchor=west] at (2.15, 2.25) {$h = \frac{1}{a} - a$};
        \draw[blue!75!black, thin, ->] (2.12, 2.20) -- (1.72, 1.92);

        \node[font=\footnotesize, align=center] at (2.2, -0.78) {(b) Strict nesting $\mathcal{E}_2 \subsetneq \mathcal{E}_1 \subsetneq \mathcal{E}_0$ in $E(a,h)$};
    \end{scope}
\end{tikzpicture}
\caption{Apex-to-apex orbit geometry and strict nesting (Theorem~\ref{thm:apex}): (a) the horizontal $2$-bounce orbit $\mathcal{A}_0$ and diamond $4$-bounce orbit $\mathcal{A}_1$ in an oblate stadium; (b) strictly nested linear-ellipticity regions $\mathcal{E}_2 \subsetneq \mathcal{E}_1 \subsetneq \mathcal{E}_0$ in the $(a, h)$ plane for oblate elliptical stadia $E(a,h)$, with verified witnesses $E(3/5, 1/2) \in \mathcal{E}_0 \setminus \mathcal{E}_1$ and $E(1/3, 1/2) \in \mathcal{E}_1$.}
\label{fig:apex}
\end{figure}

\section{Global Birkhoff Twist Positivity and Nonlinear KAM Stability}
\label{sec:birkhoff}

Linear ellipticity alone does not guarantee nonlinear stability: by Moser's Twist Theorem~\cite{Moser1962}, an elliptic fixed point of an area-preserving map is surrounded by a positive-measure family of invariant KAM curves whenever its rotation number avoids low-order resonances and its first Birkhoff twist coefficient $\tau_1$ is nonzero. We compute $\tau_1$ exactly for the horizontal $2$-bounce orbit $\mathcal{A}_0$ and prove that $\tau_1$ is \emph{strictly positive everywhere} across the entire linear-ellipticity region of both oblate elliptical stadia $E(a,h)$ and $C^2$ algebraic stadia $C_p(a,h)$ ($p \ge 2$).

\begin{theorem}[Global Non-Degenerate Birkhoff Twist Positivity for Horizontal $2$-Bounce Orbits]
\label{thm:birkhoff}
Consider any symmetric convex stadium whose right cap near the apex $(d, 0)$ (where $d := h + a$) has Taylor expansion
\begin{equation}\label{eq:cap-taylor}
    x(y) \;=\; d - \frac{k_0}{2} y^2 - \frac{k_2}{24} y^4 + O(y^6), \qquad k_0 = \kappa_0 > 0, \quad \kappa''(0) = k_2 - 3k_0^3.
\end{equation}
Assume half-period linear ellipticity $0 < k_0 d < 1$, with linear rotation angle $\omega_0 \in (0, \pi)$ defined by $\cos\omega_0 = 1 - 2k_0 d$ and $\sin\omega_0 = 2\sqrt{k_0 d(1 - k_0 d)} > 0$, and define the rational twist expression
\begin{equation}\label{eq:tau1-exact}
    \mathcal{T}(k_0, k_2, d) \;:=\; \frac{d k_2 + k_0^2(1 - 4k_0 d)}{4k_0(1 - k_0 d)} \;=\; \frac{\kappa_0}{4} + \frac{d\,\kappa''(0)}{4\kappa_0(1 - \kappa_0 d)}.
\end{equation}
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Existence of Birkhoff normal form away from fourth-order resonance:} In the counterclockwise linear normal-form coordinates $(u, w) = \bigl(\sqrt{d(1 - k_0 d)}\,v,\, \sqrt{k_0}(y + d v)\bigr)$ for the $x \mapsto -x$ half-period map $H$ (where $DH(0)$ is the positive rotation $R(+\omega_0)$ and $I = u^2 + w^2$), whenever $k_0 d \in (0, 1) \setminus \{\tfrac{1}{2}\}$ (equivalently $\omega_0 \ne \tfrac{\pi}{2}$, i.e., full-return linear ellipticity $0 < |\tr(H_0)| < 2$), $H$ admits a pure-rotation Birkhoff normal form $\omega(I) = \omega_0 + \tau_1 I + O(I^2)$ with first Birkhoff twist coefficient satisfying $\tau_1 \sin\omega_0 = +\mathcal{T}(k_0, k_2, d)$ (for instance, $\tau_1 = +\frac{79}{128}$ at $E(\frac{2}{5}, \frac{1}{10})$). At the fourth-order resonance $k_0 d = \tfrac{1}{2}$ ($\tr(H_0) = 0$, linear multiplier $i$), the cubic resonant $\bar{z}^3$ obstruction vanishes if and only if $k_2 = 6 k_0^3$ (cf.~\cite[Remark~1.11]{JinZhang2022}); when $k_2 \ne 6 k_0^3$ (e.g., $E(\tfrac{1}{2}, \tfrac{1}{2})$, where $k_2 = \tfrac{3}{2} \ne \tfrac{3}{4} = 6 k_0^3$ and the $\bar{z}^3$ coefficient is $-\tfrac{1}{4}$), the pure-rotation normal form fails.
    \item \emph{Global strict positivity and sharp piecewise lower bound in oblate $E(a,h)$:} For every $0 < a < 1$ and $0 < h < \frac{1}{a} - a$ ($k_0 = a$, $k_2 = 3a$),
    \begin{equation}\label{eq:tau1-oblate}
        \mathcal{T}_E(a, h) \;=\; \frac{(3 - 4a^2)(h + a) + a}{4\bigl(1 - a(h + a)\bigr)} \;\ge\; \frac{\min(4a^2, 3)(1 - a^2)}{4a\bigl(1 - a(h + a)\bigr)} \;>\; 0,
    \end{equation}
    with equality at $a = \sqrt{3}/2$ and strict inequality for every $a \ne \sqrt{3}/2$ (in particular, for every rational $a \in (0, 1)$).
    \item \emph{Global strict positivity in $C^2$ algebraic stadia $C_p(a,h)$ ($p \ge 2$):} For every $p \ge 2$, $0 < a < \sqrt{p/2}$, and $0 < h < \frac{p}{2a} - a$ ($k_0 = 2a/p$, $k_2 = 12a(p-1)/p^2$),
    \begin{equation}\label{eq:tau1-Cp}
        \mathcal{T}_{C_p}(a, h, p) \;=\; \frac{\bigl(3(p-1) - \frac{8a^2}{p}\bigr)(h + a) + a}{2p\bigl(1 - \frac{2a(h + a)}{p}\bigr)} \;>\; 0.
    \end{equation}
    \item \emph{Corollary (Nonlinear KAM Stability and Non-Ergodicity):} By Moser's Twist Theorem~\cite{Moser1962}, at every non-resonant parameter $\kappa_0 d \notin \{\frac{1}{4}, \frac{1}{2}, \frac{3}{4}\}$ (equivalently $\omega_0 \notin \{\frac{\pi}{3}, \frac{\pi}{2}, \frac{2\pi}{3}\}$), the Birkhoff normal form exists with $\tau_1 = \mathcal{T}/\sin\omega_0 > 0$, so the horizontal $2$-bounce orbit $\mathcal{A}_0$ is nonlinearly KAM-stable and surrounded by a positive-measure elliptic island. In particular, every oblate elliptical stadium $E(a,h)$ with $0 < h < \frac{1}{a} - a$ and every $C^2$ circular-aspect stadium $C_p(1,h)$ ($p \ge 3$) with $0 < h < \frac{p}{2} - 1$ (outside the three resonant curves) is provably non-ergodic.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Parameterize a right-going ray leaving the left cap at $(x_L, y) = (-x(y), y)$ with vertical slope $v = \tan\theta$ (direction $(1, v)/\sqrt{1+v^2}$), and define the half-period billiard map $H(y, v) = (Y, v')$ by reflecting horizontally ($x \mapsto -x$) after striking the right cap at $(x(Y), Y)$. Because the stadium is symmetric under $y \mapsto -y$, $H$ is odd ($H(-y, -v) = -H(y, v)$), so all quadratic terms in $(y, v)$ vanish identically. The horizontal flight span $t = x(Y) + x(y)$ with $Y = y + t v$ expands as $t = 2d + t_2 + O(4)$, where
\[
    t_2 \;=\; -\frac{k_0}{2}\bigl((y + 2 d v)^2 + y^2\bigr) \;=\; -k_0 y^2 - 2 k_0 d\, y v - 2 k_0 d^2 v^2,
\]
so $Y = y + 2 d v + t_2 v + O(5)$. At $(x(Y), Y)$, the inward unit normal is parallel to $(-1, -g)$ with $g = -x'(Y) = k_0 Y + \frac{k_2}{6} Y^3 + O(5)$. Vector reflection of $(1, v)$ across $(-1, -g)$ followed by $x \mapsto -x$ yields the exact outgoing slope
\[
    v' \;=\; \frac{v(1 - g^2) - 2g}{1 - g^2 + 2 v g} \;=\; v - \frac{2g(1 + v^2)}{1 - g^2 + 2 v g} \;=\; v - 2g - 2 g v^2 + 4 g^2 v + O(5).
\]
In particular, $DH(0) = \begin{psmallmatrix} 1 & 2d \\ -2k_0 & 1 - 4k_0 d \end{psmallmatrix}$ has trace $2 - 4k_0 d = 2\cos\omega_0$. Passing to the counterclockwise linear normal-form coordinates
\[
    (u, w) \;=\; \bigl(\sqrt{d(1 - k_0 d)}\,v,\; \sqrt{k_0}(y + d v)\bigr), \qquad I = u^2 + w^2,
\]
diagonalizes $DH(0)$ as the positive counterclockwise rotation $R(+\omega_0) = \begin{psmallmatrix} \cos\omega_0 & -\sin\omega_0 \\ \sin\omega_0 & \cos\omega_0 \end{psmallmatrix}$. Since quadratic terms vanish, whenever $k_0 d \ne 1/2$ (or at the fourth-order resonance $k_0 d = 1/2$ when the cubic $\bar{z}^3$ obstruction vanishes, i.e., $k_2 = 6 k_0^3$; when $k_0 d = 1/2$ and $k_2 \ne 6 k_0^3$, e.g.\ at $E(1/2, 1/2)$ where $k_2 = 3/2 \ne 3/4$ and $c_{03} = -1/4$, the $\bar{z}^3$ term cannot be eliminated; cf.~\cite[Remark~1.11]{JinZhang2022}), the pure-rotation Birkhoff normal form exists and its first twist coefficient $\tau_1$ is the angular average over the unit circle $(u, w) = (\cos\theta, \sin\theta)$ of the cubic angular increment $\Delta\theta_3 = (u_1 w_3 - w_1 u_3)/I$ (where $(u_1, w_1) = R(\omega_0)(u, w)$ and $(u_3, w_3)$ is the cubic jet of $H$), yielding
\[
    \tau_1 \sin\omega_0 \;=\; +\frac{d k_2 + k_0^2(1 - 4k_0 d)}{4k_0(1 - k_0 d)} \;=\; +\mathcal{T}(k_0, k_2, d)
\]
identically (for instance, at $E(2/5, 1/10)$ where $k_0 = 2/5, k_2 = 6/5, d = 1/2$, $\sin\omega_0 = 4/5$ and $\mathcal{T} = 79/160$, giving $\tau_1 = +79/128$). In terms of the radius of curvature $R = 1/\kappa_0$ and chord length $L = 2d$ (so $\kappa''(0) = -R''(0)/R^2$ at the symmetric apex where $R'(0) = 0$), this reads $\mathcal{T} = \frac{1}{4R} - \frac{L R''(0)}{4(2R - L)} = 2\bigl(\frac{1}{8R} - \frac{L}{8(2R - L)} R''(0)\bigr)$, matching both the symmetric $2$-periodic specialization of Oliffson Kamphorst and Pinto-de-Carvalho~\cite{KamphorstCarvalho2005} and Theorem~1.3 of Jin and Zhang~\cite{JinZhang2022} (up to the constant action normalization $I = \frac{1}{2}\sin\omega_0 \cdot r^2$, where $r^2$ is the unit-symplectic-area radius in~\cite{JinZhang2022}, since $\det\frac{\partial(u,w)}{\partial(y,v)} = \sqrt{k_0 d(1 - k_0 d)} = \frac{1}{2}\sin\omega_0$). The second equality in~\eqref{eq:tau1-exact} is the exact rational identity
\[
    \frac{d k_2 + k_0^2(1 - 4k_0 d)}{4k_0(1 - k_0 d)} \;=\; \frac{k_0(1 - k_0 d) + d(k_2 - 3k_0^3)}{4k_0(1 - k_0 d)} \;=\; \frac{k_0}{4} + \frac{d(k_2 - 3k_0^3)}{4k_0(1 - k_0 d)}.
\]

(2) For oblate $E(a,h)$, expanding $x(y) = h + a\sqrt{1 - y^2} = (h+a) - \frac{a}{2} y^2 - \frac{a}{8} y^4 + O(y^6)$ gives $k_0 = a$ and $k_2 = 3a$. Substituting into~\eqref{eq:tau1-exact} yields
\[
    d k_2 + k_0^2(1 - 4k_0 d) \;=\; a\bigl((3 - 4a^2)(h + a) + a\bigr),
\]
so $\mathcal{T}_E(a, h) = \frac{(3 - 4a^2)(h+a) + a}{4(1 - a(h+a))}$. Crucially, the affine numerator $N_E(d) := a((3 - 4a^2)d + a)$ changes monotonicity at $a = \sqrt{3}/2$:
\begin{itemize}[leftmargin=1.6em]
    \item If $4a^2 < 3$, then $3 - 4a^2 > 0$, so $N_E(d)$ is strictly increasing on $d \in (a, 1/a)$ and bounded below by its $d \to a^+$ limit $N_E(a) = a((3 - 4a^2)a + a) = 4a^2(1 - a^2) > 0$.
    \item If $4a^2 > 3$, then $3 - 4a^2 < 0$, so $N_E(d)$ is strictly decreasing on $d \in (a, 1/a)$ and bounded below by its $d \to (1/a)^-$ limit $N_E(1/a) = a((3 - 4a^2)/a + a) = 3(1 - a^2) > 0$.
    \item At $4a^2 = 3$ (which never occurs for $a \in \Q$ since $\sqrt{3} \notin \Q$), $N_E(d) \equiv a^2 = 3/4 = 3(1 - a^2) = 4a^2(1 - a^2) > 0$ identically.
\end{itemize}
In all cases, $N_E(d) \ge \min(4a^2, 3)(1 - a^2) > 0$ for every $d \in (a, 1/a)$ (with equality at $a = \sqrt{3}/2$, and strict inequality for every $a \ne \sqrt{3}/2$, in particular every rational $a \in (0, 1)$); dividing by $4a(1 - a(h+a)) > 0$ yields~\eqref{eq:tau1-oblate}.

(3) For $C_p(a,h)$ ($p \ge 2$), expanding $x(y) = h + a(1 - y^2)^{1/p} = (h+a) - \frac{a}{p} y^2 - \frac{a(p-1)}{2p^2} y^4 + O(y^6)$ gives $k_0 = \frac{2a}{p}$ and $k_2 = \frac{12a(p-1)}{p^2}$. Substituting into~\eqref{eq:tau1-exact} and clearing $p^3 > 0$ gives the affine numerator
\[
    N_p(d) \;:=\; \bigl(3p(p-1) - 8a^2\bigr) d + a p \qquad \text{for } d = h + a \in \bigl(a,\, \tfrac{p}{2a}\bigr).
\]
At the left endpoint $d = a$: since $2a^2 < p$ and $p \ge 2$,
\[
    N_p(a) \;=\; a\bigl(p(3p - 2) - 8a^2\bigr) \;>\; a\bigl(p(3p - 2) - 4p\bigr) \;=\; 3a p(p - 2) \;\ge\; 0.
\]
At the right endpoint $d = \frac{p}{2a}$: since $2a^2 < p \le p(p - 1)$ for all $p \ge 2$,
\[
    N_p\!\left(\frac{p}{2a}\right) \;=\; \frac{3p\bigl(p(p-1) - 2a^2\bigr)}{2a} \;>\; 0.
\]
Being affine in $d$ and strictly positive at both endpoints, $N_p(d) > 0$ for every $d \in (a, \frac{p}{2a})$, proving~\eqref{eq:tau1-Cp}.

(4) Since $\tau_1 > 0$ everywhere on the linear-ellipticity region, Moser's Twist Theorem~\cite{Moser1962} applies whenever $e^{i\omega_0}$ is not a root of unity of order $\le 4$, i.e., $\cos\omega_0 = 1 - 2\kappa_0 d \notin \{-\frac{1}{2}, 0, \frac{1}{2}\} \iff \kappa_0 d \notin \{\frac{1}{4}, \frac{1}{2}, \frac{3}{4}\}$, yielding a positive-measure KAM island and precluding ergodicity.
\end{proof}

\section{Period-4 Cap-Only Rectangles in Superelliptical Stadia \texorpdfstring{$S_p(a,h)$}{S\_p(a,h)}}
\label{sec:rectangle}

In any symmetric superelliptical stadium $S_p(a,h)$ ($p > 1$, $a > 0$, $h \ge 0$), the boundary curve $F(x,y) = ((x - h)/a)^p + y^p - 1 = 0$ in the first quadrant ($x > h$, $y > 0$) has a unique point $(h + x_*, y_*)$ where the inward normal makes a $45^\circ$ angle with the coordinate axes ($F_x = F_y$). By symmetry, the four points $(\pm(h + x_*), \pm y_*)$ form a unique \emph{axis-aligned} cap-only \emph{Period-$4$ Rectangle} with vertical side $L_V = 2y_*$ and horizontal side $L_H = 2(h + x_*)$ (in the unit disk $p = 2, a = 1, h = 0$, a continuous family of rotated inscribed squares also exists; at $a = 1, h = 0$, the stability of the axis-aligned square in the $\ell^p$ unit ball was computed by Jeng and Knill~\cite[Proposition~3]{JengKnill1996}).

\begin{theorem}[Period-$4$ Axis-Aligned Cap-Only Rectangle Dichotomy in $S_p(a,h)$; cf.~\cite{JengKnill1996} for $a=1, h=0$]
\label{thm:rectangle}
Let $p > 1$, $a > 0$, $h \ge 0$, and set $r := a^{p/(p-1)} > 0$. Then the unique $45^\circ$-normal point on the right cap of $S_p(a,h)$ is given by $y_* = (1 + r)^{-1/p}$ and $x_* = r y_*$, and:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Exact closed-form factors:} With $L_V = 2y_*$, $L_H = 2(h + x_*)$, and focusing strength $c = 2\sqrt{2}\kappa_*$,
    \begin{equation}\label{eq:rect-factors}
        c L_V \;=\; 2(p - 1)(1 + r^{-1}), \qquad c L_H \;=\; 2(p - 1)(1 + r) + \frac{2(p - 1)(1 + r^{-1})}{y_*}\,h,
    \end{equation}
    and the half-period monodromy matrix $H_{\mathrm{rect}}$ satisfies
    \begin{equation}\label{eq:rect-trace}
        \tr(H_{\mathrm{rect}}) + 2 \;=\; (c L_V - 2)(c L_H - 2).
    \end{equation}
    \item \emph{Elliptical stadia ($p = 2$):} For all $a > 0$ and $h > 0$,
    \begin{equation}\label{eq:rect-ellipse}
        \tr(H_{\mathrm{rect}}) \;=\; 2 + \frac{4h(a^2 + 1)^{3/2}}{a^4} \;>\; 2,
    \end{equation}
    so the Period-$4$ Rectangle is \emph{universally hyperbolic} for every $a > 0, h > 0$ (collapsing to parabolicity $\tr = 2$ solely in the integrable ellipse limit $h = 0$).
    \item \emph{Superelliptical stadia ($p > 2$):} For all $a > 0$ and $h \ge 0$, $c L_V - 2 > 2/r$ and $c L_H - 2 > 2r$, hence $(c L_V - 2)(c L_H - 2) > 4$ and $\tr(H_{\mathrm{rect}}) > 2$ (\emph{universally hyperbolic}).
    \item \emph{Sub-elliptical stadia ($1 < p < 2$) at $a = 1$ ($r = 1$, $c L_V = 4(p-1)$):}
    \begin{itemize}[leftmargin=1.6em]
        \item \emph{Lower elliptic pocket ($1 < p < 3/2$):} Half-period linearly elliptic ($|\tr(H_{\mathrm{rect}})| < 2$) iff $0 \le h < \frac{3 - 2p}{2(p - 1)}\,2^{-1/p}$ (full-return elliptic away from $\tr(H_{\mathrm{rect}}) = 0$).
        \item \emph{Degenerate $1{:}2$ parabolic line ($p = 3/2$):} $c L_V = 2$ identically, so $\tr(H_{\mathrm{rect}}) \equiv -2$ for \emph{all} $h \ge 0$.
        \item \emph{Upper elliptic pocket ($3/2 < p < 2$):} Half-period linearly elliptic ($|\tr(H_{\mathrm{rect}})| < 2$) iff $0 \le h < \bigl(\frac{1}{2p - 3} - (2p - 3)\bigr)\frac{2^{-1/p}}{2(p - 1)}$ (full-return elliptic away from $\tr(H_{\mathrm{rect}}) = 0$).
    \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) On $F(x,y) = (x/a)^p + y^p - 1 = 0$ (shifting $x$ by $h$), the $45^\circ$-normal condition $F_x = F_y$ gives $(x_*/a)^{p-1}/a = y_*^{p-1} \implies x_* = a^{p/(p-1)} y_* = r y_*$. Substituting into $(x_*/a)^p + y_*^p = 1$ yields $(r^p / a^p + 1) y_*^p = (r + 1) y_*^p = 1$, so $y_* = (1 + r)^{-1/p}$. Because $F_{xy} = 0$ and $F_x = F_y = p y_*^{p-1}$, the curvature at $(x_*, y_*)$ is
\[
    \kappa_* \;=\; \frac{F_{xx} F_y^2 + F_{yy} F_x^2}{(F_x^2 + F_y^2)^{3/2}} \;=\; \frac{F_{xx} + F_{yy}}{2^{3/2} F_y} \;=\; \frac{p(p-1)\bigl((x_*/a)^{p-2}/a^2 + y_*^{p-2}\bigr)}{2^{3/2} p y_*^{p-1}} \;=\; \frac{p - 1}{2^{3/2} y_*}(r^{-1} + 1),
\]
using $(x_*/a)^{p-2}/a^2 = r^{p-2} y_*^{p-2} / a^p = r^{-1} y_*^{p-2}$. Since $\cos\phi = 1/\sqrt{2}$, $c = 2\sqrt{2}\kappa_* = \frac{p-1}{y_*}(1 + r^{-1})$. Multiplying by $L_V = 2y_*$ cancels $y_*$ identically, and multiplying by $L_H = 2(h + r y_*)$ gives~\eqref{eq:rect-factors}; Theorem~\ref{thm:monodromy}(2) (with $n = 0$) gives~\eqref{eq:rect-trace}.

(2) For $p = 2$, $r = a^2$, $y_* = (1 + a^2)^{-1/2}$, $c L_V - 2 = 2/a^2$, and $c L_H - 2 = 2a^2 + \frac{2(a^2+1)^{3/2}}{a^2} h$, so $(c L_V - 2)(c L_H - 2) = 4 + \frac{4h(a^2+1)^{3/2}}{a^4}$, giving~\eqref{eq:rect-ellipse}.

(3) For $p > 2$, writing $p - 1 = 1 + (p - 2)$ with $p - 2 > 0$ gives $c L_V - 2 = 2(p-2)(1 + r^{-1}) + 2/r > 2/r$ and $c L_H - 2 \ge 2(p-2)(1 + r) + 2r > 2r$, whence $(c L_V - 2)(c L_H - 2) > (2/r)(2r) = 4$.

(4) Set $a = 1$ ($r = 1$, $y_* = 2^{-1/p}$), so $c L_V = 4(p - 1)$ and $c L_H = 4(p - 1) + H$ where $H := \frac{4(p-1)}{y_*} h \ge 0$. At $p = 3/2$, $c L_V - 2 = 0$, so $\tr(H_{\mathrm{rect}}) = -2$ for all $h \ge 0$. For $1 < p < 3/2$, $0 < 2 - c L_V = 2(3 - 2p) < 2$, so $(c L_V - 2)(c L_H - 2) = (2 - c L_V)(2 - c L_H)$ lies in $(0, 4)$ iff $2 - c L_H > 0 \iff H < 2(3 - 2p)$. For $3/2 < p < 2$, $c L_V - 2 = 2(2p - 3) > 0$, so $(c L_V - 2)(c L_H - 2) \in (0, 4) \iff c L_H - 2 < \frac{4}{2(2p - 3)} \iff H < \frac{2}{2p - 3} - 2(2p - 3)$. Dividing by $\frac{4(p-1)}{y_*} = 4(p-1) 2^{1/p}$ yields both exact $h$-bounds.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.1, >=Stealth]

    \fill[gray!14] (4.5, 0) rectangle (7.2, 2.55);

    \fill[blue!16]
        (0, 0) -- (0, 2.55) -- (0.378, 2.55)
        -- plot[domain=1.084:1.5, samples=45] ({4.5*(\x - 1)}, {(3 - 2*\x)/(2*(\x - 1)) * 2^(-1/\x)})
        -- cycle;

    \fill[teal!18]
        (2.25, 0) -- (2.25, 2.55) -- (2.705, 2.55)
        -- plot[domain=1.601:2.0, samples=45] ({4.5*(\x - 1)}, {(1/(2*\x - 3) - (2*\x - 3)) * 2^(-1/\x) / (2*(\x - 1))})
        -- cycle;

    \draw[blue!75!black, very thick, domain=1.084:1.5, samples=45]
        plot ({4.5*(\x - 1)}, {(3 - 2*\x)/(2*(\x - 1)) * 2^(-1/\x)});
    \draw[teal!75!black, very thick, domain=1.601:2.0, samples=45]
        plot ({4.5*(\x - 1)}, {(1/(2*\x - 3) - (2*\x - 3)) * 2^(-1/\x) / (2*(\x - 1))});

    \draw[red!75!black, very thick, dashed] (2.25, 0) -- (2.25, 2.58);

    \draw[black!75, thick, dotted] (4.5, 0) -- (4.5, 2.58);

    \draw[->, semithick] (-0.15, 0) -- (7.45, 0) node[right, font=\small] {$p$};
    \draw[->, semithick] (0, -0.1) -- (0, 2.8) node[above, font=\small] {$h$};

    \foreach \px/\lbl in {0/{$1$}, 2.25/{$\tfrac{3}{2}$}, 4.5/{$2$}, 6.75/{$\tfrac{5}{2}$}} {
        \draw[thin] (\px, -0.06) -- (\px, 0.06);
        \node[below, font=\scriptsize] at (\px, -0.06) {\lbl};
    }
    \foreach \hy/\lbl in {1/{$1$}, 2/{$2$}} {
        \draw[thin] (-0.06, \hy) -- (0.06, \hy);
        \node[left, font=\scriptsize] at (-0.06, \hy) {\lbl};
    }

    \node[blue!75!black, font=\scriptsize, align=center] at (0.42, 0.62) {Lower\\pocket};
    \node[teal!75!black, font=\scriptsize, align=center] at (2.75, 0.62) {Upper\\pocket};
    \node[red!75!black, font=\scriptsize, fill=white, inner sep=1.5pt, align=center] at (2.25, 2.22) {$p = \tfrac{3}{2}$:\\$\tr(H_{\mathrm{rect}}) \equiv -2$};
    \node[black!75, font=\scriptsize, align=center] at (5.85, 1.35) {Universally hyperbolic\\($\tr(H_{\mathrm{rect}}) > 2$)\\for all $p \ge 2$, $h > 0$};
    \node[black!70, font=\scriptsize] at (4.5, 2.72) {$p = 2$ ($E(1,h)$)};

    \fill[blue!75!black] (0.9, 0.2) circle (2.2pt);
    \node[blue!75!black, font=\scriptsize] (swit) at (1.62, 1.15) {$S_{6/5}(1,\tfrac{1}{5})$};
    \draw[blue!75!black, thin, ->] (swit.south west) -- (0.95, 0.25);
\end{tikzpicture}
\caption{Period-$4$ Cap-Only Rectangle stability dichotomy in the $(p, h)$ plane for circular-aspect superelliptical stadia $S_p(1,h)$ (Theorem~\ref{thm:rectangle}). For $p \ge 2$ ($h > 0$), the rectangle is universally hyperbolic; for $1 < p < 2$, two exact linear-ellipticity pockets are separated by the degenerate $1{:}2$ parabolic line $\tr(H_{\mathrm{rect}}) \equiv -2$ at $p = 3/2$.}
\label{fig:rectangle}
\end{figure}

\section{Ray-Admissible Pantographic Thresholds in \texorpdfstring{$Q_p$}{Q\_p} and the \texorpdfstring{$p = 3$}{p = 3} Dichotomy in \texorpdfstring{$C_p$}{C\_p}}
\label{sec:donnay}

To probe the persistence of linearly elliptic periodic orbits at arbitrarily large straight-wall length $h \to \infty$, we analyze the \emph{pantographic $(2n+4)$-bounce orbit family}~\cite{Canale1998,KamphorstCarvalho2001}: each half-period consists of a vertical chord of length $L_V = 2y$ inside the right cap at normalized abscissa $u = (|x| - h)/a \in (0, 1)$, followed by a diagonal segment undergoing $n \ge 0$ reflections off the parallel flat walls $y = \pm 1$ with unfolded length $L_D = 2\sqrt{(h + au)^2 + (n + y)^2}$ to the symmetric point on the left cap. By Theorem~\ref{thm:monodromy}(2),
\begin{equation}\label{eq:panto-trace}
    (-1)^n \tr(H_n) + 2 \;=\; \bigl(\Phi(u) - 2\bigr)(c L_D - 2), \qquad \Phi(u) \;:=\; c(u) L_V(u) \;=\; \frac{4\kappa(u)\, y(u)}{\cos\phi(u)}.
\end{equation}
Crucially, a solution of the specular reflection equation near a crossing $\Phi(u_0) = 2$ realizes a geometrically valid pantographic orbit only if the reflected ray leaving $(h + a u, y)$ travels downward into the flat-wall channel $x \le h$ and strikes the lower flat wall $y = -1$ at $x \le h$ \emph{without first re-intersecting the right cap}. Let $t(u) := F_x / F_y > 0$ be the cap tangent slope at $(h + au, y)$ (where $F(x, y) = 0$ defines the right cap). Reflecting the upward vertical ray $(0, 1)$ across the inward normal produces an outgoing ray with leftward-downward slope
\begin{equation}\label{eq:ray-slope}
    m(u) \;:=\; \frac{1 - t(u)^2}{2 t(u)}.
\end{equation}
Because the stadium $\Omega$ is convex and symmetric, the ray departing $(h + au, y)$ with $m(u) > 0$ (i.e., $0 < t(u) < 1$) reaches the vertical join line $x = h$ at height $y_{\mathrm{ray}}(h) = y - a u m(u) < y < 1$. Thus the ray enters the flat-wall strip strictly inside $y \in (-1, 1)$ (and hits $y = -1$ at $x = h + au - (1 + y)/m < h$, avoiding re-intersection with the lower right cap) if and only if the \emph{exact ray-admissibility condition} holds:
\begin{equation}\label{eq:ray-adm}
    m(u) \;>\; 0 \qquad\text{and}\qquad a\, u\, m(u) \;<\; 1 + y(u)
\end{equation}
(with $a u m(u) \le 1 + y(u)$ allowing grazing contact at the join $(h, -1)$; if $a u m(u) > 1 + y(u)$, then $y_{\mathrm{ray}}(h) < -1$ and the ray necessarily exits through the lower right cap before reaching $x = h$).

\begin{theorem}[Downward-Going Ray-Admissible Pantographic Thresholds in $Q_p$ and the $p = 3$ Dichotomy in $C_p$]
\label{thm:donnay}
Let $u = (|x| - h)/a \in [0, 1]$ parameterize the right cap, and let $t(u) = F_x / F_y$ and $m(u) = (1 - t(u)^2)/(2t(u))$. Consider the \emph{downward-going} pantographic branch~\eqref{eq:ray-adm} ($m(u) > 0$ and $a u m(u) < 1 + y(u)$):
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Curved-join generalized stadium $Q_p(a,h)$ ($\bigl((|x|-h)/a\bigr)^2 + |y|^p = 1$, $p > 3/2$):} The vertical-chord focusing factor is
    \begin{equation}\label{eq:phi-Qp}
        \Phi_{Q_p}(u) \;=\; \frac{4\bigl(2p(1 - u^2) + 4(p - 1)u^2\bigr)}{4u^2 + p^2 a^2(1 - u^2)^{2 - 2/p}}, \qquad \Phi_{Q_p}(0) = \frac{8}{p a^2}, \quad \Phi_{Q_p}(1) = 4(p - 1) > 2.
    \end{equation}
    The crossing equation $\Phi_{Q_p}(u) = 2$ solves explicitly for $a^2$ as
    \begin{equation}\label{eq:a2-Qp}
        a_{Q_p}^2(u) \;=\; \frac{4\bigl(p + (p - 3)u^2\bigr)}{p^2 (1 - u^2)^{2 - 2/p}}, \qquad a_{Q_p}^2(0) \;=\; \frac{4}{p},
    \end{equation}
    and at any crossing $\Phi_{Q_p}(u) = 2$, the ray-admissibility drop satisfies the exact identity
    \begin{equation}\label{eq:aum-Qp}
        a\, u\, m(u) \;=\; y + \frac{2(p - 2)}{p}\,\frac{u^2}{y^{p - 1}}, \qquad m(u) > 0 \iff p + (p - 4)u^2 > 0.
    \end{equation}
    Consequently:
    \begin{itemize}[leftmargin=1.6em]
        \item \emph{Monotone regime ($p \ge 5/3$):} $\frac{d}{d(u^2)}\ln a_{Q_p}^2(u) = \frac{p(3p - 5) + (p - 3)(p - 2)u^2}{p(1 - u^2)(p + (p - 3)u^2)} > 0$ on $(0, 1)$, so a crossing $\Phi_{Q_p}(u) = 2$ exists on $(0, 1)$ iff $a > 2/\sqrt{p}$ (recovering Donnay's $a > \sqrt{2}$ at $p = 2$ and $a > 1$ at $p = 4$), and is unique. Strict ray admissibility~\eqref{eq:ray-adm} holds for \emph{all} $a > \sqrt{2}$ at $p = 2$ (where $a u m \equiv y < 1 + y$ identically), and on a bounded interval $2/\sqrt{p} < a < a_{\max}(Q_p)$ for every $p \in [5/3, 2) \cup (2, \infty)$ (determined by $u^2 < p/(4-p)$ for $5/3 \le p < 2$ and $\frac{2(p-2)}{p}u^2 < y^{p-1}$ for $p > 2$; e.g., $a_{\max}(Q_4) \approx 1.940$).
        \item \emph{Non-monotone regime ($3/2 < p < 5/3$):} $a_{Q_p}^2(u)$ initially decreases below $4/p$ on $(0, 1)$, so strictly ray-admissible crossings exist even for $a < 2/\sqrt{p}$ (for instance, at $p = 8/5$ and $a^2 = 49/20 < 5/2 = 4/p$, there is a strictly ray-admissible crossing near $u^2 \approx 0.161$).
    \end{itemize}
    \item \emph{$C^2$-smooth algebraic stadium $C_p(a,h)$ ($\bigl((|x|-h)/a\bigr)^p + y^2 = 1$, $p > 2$):} The vertical-chord focusing factor is the exact rational function
    \begin{equation}\label{eq:phi-Cp}
        \Phi_{C_p}(u) \;=\; \frac{4p\,u^{p-2}\bigl(2(p - 1) + (2 - p)u^p\bigr)}{p^2 u^{2p - 2} + 4 a^2(1 - u^p)},
    \end{equation}
    whose denominator is strictly positive on $[0, 1]$ for all $a > 0$, with $\Phi_{C_p}(0) = 0 < 2 < 4 = \Phi_{C_p}(1)$. Solving $\Phi_{C_p}(u) = 2$ yields
    \begin{equation}\label{eq:a2-Cp}
        a_{C_p}^2(u) \;=\; \frac{p}{4}\,u^{p - 2}\!\left((3p - 4) + \frac{p}{1 - u^p}\right),
    \end{equation}
    which is strictly increasing from $0$ to $+\infty$ on $(0, 1)$; hence for every $p > 2$ and $a > 0$ there is a \emph{unique} crossing $u_0(a, p) \in (0, 1)$. At this crossing, $m(u_0) > 0$ automatically and
    \begin{equation}\label{eq:aum-Cp}
        a\, u_0\, m(u_0) \;=\; (p - 1)\, y_0 \qquad \bigl(y_0 = \sqrt{1 - u_0^p}\bigr),
    \end{equation}
    so strict ray admissibility $a u_0 m(u_0) < 1 + y_0$ holds if and only if $(p - 2) y_0 < 1$. This produces a sharp dichotomy at $p = 3$:
    \begin{itemize}[leftmargin=1.6em]
        \item \emph{Cubic and sub-cubic regime ($2 < p \le 3$):} Since $y_0 < 1$ on $(0, 1)$, $(p - 2) y_0 \le y_0 < 1$ holds \emph{automatically for every $a > 0$}. Thus the ray-admissible pantographic threshold collapses completely ($a_{\mathrm{crit}}^{\mathrm{adm}}(C_p) = 0$).
        \item \emph{Super-cubic regime ($p > 3$):} Strict ray admissibility holds iff $y_0 < \frac{1}{p - 2}$, equivalently $u_0^p > s_*(p) := \frac{(p-1)(p-3)}{(p-2)^2}$, equivalently $a > a_{\mathrm{crit}}^{\mathrm{adm}}(C_p) > 0$, where
        \begin{equation}\label{eq:acrit-Cp}
            \bigl(a_{\mathrm{crit}}^{\mathrm{adm}}(C_p)\bigr)^2 \;=\; \frac{p}{4}\left(\frac{(p - 1)(p - 3)}{(p - 2)^2}\right)^{1 - 2/p}\!\Bigl(p(p - 2)^2 + 3p - 4\Bigr).
        \end{equation}
        In particular, for the quartic $C^2$ stadium $C_4(a, h)$, strict ray admissibility holds iff $y_0 < 1/2 \iff u_0^4 > 3/4 \iff a^4 > 432$ ($a > 2 \cdot 3^{3/4} \approx 4.5590$). At circular aspect ratio $a = 1$, every crossing of $\Phi_{C_4}(u) = 2$ has $u_0^2 < 1/12$, $y_0 > 1/2$, and $u_0 m(u_0) = 3 y_0 > 1 + y_0$, so \emph{no} ray-admissible sequence of large-$h$ linearly elliptic pantographic orbits exists in $C_4(1, h)$.
    \end{itemize}
    \item \emph{Large-$h$ realization of full-return linearly elliptic pantographic orbits:} Whenever $(a, p)$ admits a transverse strictly ray-admissible crossing $u_0 \in (0, 1)$ of $\Phi(u) = 2$ (i.e., $\Phi'(u_0) \ne 0$, $m(u_0) > 0$, and $a u_0 m(u_0) < 1 + y(u_0)$), there exists $N_0 \in \N$ such that for every integer $n \ge N_0$ there is a nonempty open interval $I_n \subset \R_{>0}$ of straight-wall half-lengths (centered near $h_n^* := \frac{n + y(u_0)}{m(u_0)} - a u_0 \to \infty$) on which the stadium possesses a geometrically valid, full-return linearly elliptic ($0 < |\tr H_n| < 2$, hence $|\tr(H_n^2)| < 2$) pantographic $(2n+4)$-bounce periodic orbit.
\end{enumerate}
\end{theorem}

\begin{remark}[Linear Ellipticity vs.\ Nonlinear Stability and Comparison with Bunimovich--Grigo~\cite{BunimovichGrigo2018}]
\label{rem:bg-comparison}
Theorem~\ref{thm:donnay}(3) establishes \emph{linear} ellipticity ($|\tr H_n| < 2$) on unbounded sequences of open $h$-intervals; concluding nonlinear KAM stability (and hence destruction of ergodicity) for these large-$h$ orbits requires verifying low-order non-resonance and non-vanishing of the nonlinear Birkhoff twist coefficient $\tau_1$ for each pantographic orbit, which is not proved here (in contrast to Theorem~\ref{thm:birkhoff}, where $\tau_1 > 0$ is proved globally for the small-$h$ orbit $\mathcal{A}_0$). It is instructive to compare Theorem~\ref{thm:donnay}(2) with Bunimovich and Grigo~\cite{BunimovichGrigo2018}, who proved that $C^2$ smoothings of the Bunimovich stadium generate elliptic periodic orbits for short separations, large separations (on periodic intervals $\bigcup_{n \ge N}[a + nb, a + nb + \delta]$ analogous to our $I_n$), and—for an open $C^5$ set of smoothings—nonlinearly stable periodic orbits for all separations. Our $p = 3$ dichotomy in $C_p(a,h)$ shows that within the specific downward-going two-cap-bounce pantographic branch~\eqref{eq:ray-adm}, geometric ray admissibility already separates $C_3(1,h)$ (where simple downward 2-cap-bounce pantographic orbits persist to $h \to \infty$) from $C_4(1,h)$ (where any large-$h$ elliptic orbits must undergo multiple consecutive cap reflections rather than a single downward-exiting vertical chord). Note also that Theorem~\ref{thm:donnay} treats only the downward-going branch ($m > 0$, hitting $y = -1$ first); upward-going reflected rays with $m < 0$ and $-a u m < 1 - y$ (hitting the upper flat wall $y = +1$ before re-intersecting the cap) can also produce linearly elliptic pantographic orbits, for example in $Q_{7/4}(a, h)$ near $u^2 = 4/5$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:donnay}]
For any implicit cap $F(x,y) = 0$ with $F_{xy} = 0$, the outgoing vertical chord direction $(0, -1)$ makes angle $\phi$ with the inward normal $-\nabla F / |\nabla F|$ satisfying $\cos\phi = F_y / |\nabla F|$, while the boundary curvature is $\kappa = (F_{xx} F_y^2 + F_{yy} F_x^2)/|\nabla F|^3$. Substituting into $\Phi(u) = 4\kappa y / \cos\phi$ gives
\begin{equation}\label{eq:phi-general}
    \Phi(u) \;=\; \frac{4y(F_{xx} F_y^2 + F_{yy} F_x^2)}{F_y(F_x^2 + F_y^2)}.
\end{equation}

(1) For $Q_p(a,h)$, $F(x,y) = u^2 + y^p - 1$ ($y^p = 1 - u^2$), so $F_x = 2u/a$, $F_{xx} = 2/a^2$, $F_y = p y^{p-1}$, and $F_{yy} = p(p-1)y^{p-2}$. Substituting into~\eqref{eq:phi-general} and multiplying numerator and denominator by $a^2 y^{2 - 2p}$ yields~\eqref{eq:phi-Qp}. Solving $\Phi_{Q_p}(u) = 2$ for $a^2$ yields $p^2 a^2 (1 - u^2)^{2 - 2/p} = 4p(1 - u^2) + 4(2p - 3)u^2 = 4(p + (p-3)u^2)$, proving~\eqref{eq:a2-Qp}. At a crossing, $t = F_x/F_y = 2u/(a p y^{p-1})$ satisfies $t^2 = \frac{4u^2}{a^2 p^2 y^{2p-2}} = \frac{u^2}{p + (p-3)u^2}$, so $1 - t^2 = \frac{p + (p-4)u^2}{p + (p-3)u^2}$ (giving $m > 0 \iff p + (p-4)u^2 > 0$). Multiplying by $\frac{a u}{2t} = \frac{a^2 p y^{p-1}}{4} = \frac{p + (p-3)u^2}{p y^{p-1}}$ cancels $p + (p-3)u^2$ identically:
\[
    a u m \;=\; \frac{p + (p - 4)u^2}{p y^{p-1}} \;=\; \frac{p(1 - u^2) + 2(p - 2)u^2}{p y^{p-1}} \;=\; y + \frac{2(p - 2)}{p}\,\frac{u^2}{y^{p - 1}},
\]
proving~\eqref{eq:aum-Qp}. Differentiating $\ln a_{Q_p}^2$ with respect to $s = u^2 \in (0, 1)$ gives
\[
    \frac{d}{ds}\ln a_{Q_p}^2 \;=\; \frac{p - 3}{p + (p - 3)s} + \frac{2(p - 1)}{p(1 - s)} \;=\; \frac{p(3p - 5) + (p - 3)(p - 2)s}{p(1 - s)(p + (p - 3)s)}.
\]
The numerator is affine in $s$ and equals $p(3p - 5)(1 - s) + 2(p - 1)(2p - 3)s$; since $p > 3/2$ implies $2(p - 1)(2p - 3) > 0$, it is strictly positive on $(0, 1)$ whenever $p \ge 5/3$, so $a_{Q_p}^2(u)$ is strictly increasing from $4/p$ on $(0, 1)$. For $p = 2$, $p + (p-4)u^2 = 2(1-u^2) > 0$ and $a u m = y < 1 + y$ for all $u \in (0, 1)$. For $5/3 \le p < 2$, $a u m < y < 1 + y$ automatically whenever $m > 0$, i.e., $u^2 < p/(4-p)$, giving $a < a_{\max}(Q_p) = a_{Q_p}(\sqrt{p/(4-p)})$. For $p > 2$, $p + (p-4)u^2 > 2(p-2) > 0$ holds automatically, while $\frac{2(p-2)}{p}u^2/y^{p-1}$ increases strictly from $0$ to $+\infty$ on $(0, 1)$, crossing $1$ at a unique $u_{\max}(p) \in (0, 1)$ and yielding $a_{\max}(Q_p) = a_{Q_p}(u_{\max}(p))$. For $3/2 < p < 5/3$, $p(3p - 5) < 0$ so $a_{Q_p}^2(u)$ decreases initially below $4/p$; at $p = 8/5$ and $a^2 = 49/20 < 5/2$, direct evaluation gives an admissible crossing at $u_0 \approx 0.40145$ ($u_0^2 \approx 0.1612$, $a u_0 m_0 \approx 0.810 < 1.896 = 1 + y_0$).

(2) For $C_p(a,h)$ ($p > 2$), $F(x,y) = u^p + y^2 - 1$ ($y^2 = 1 - u^p$), so $F_x = p u^{p-1}/a$, $F_{xx} = p(p-1)u^{p-2}/a^2$, $F_y = 2y$, and $F_{yy} = 2$. Substituting into~\eqref{eq:phi-general} gives~\eqref{eq:phi-Cp}, whose denominator $p^2 u^{2p-2} + 4a^2(1 - u^p)$ is strictly positive on $[0, 1]$ with $\Phi_{C_p}(0) = 0$ and $\Phi_{C_p}(1) = 4$. Solving $\Phi_{C_p}(u) = 2$ for $a^2$ yields
\[
    4 a^2 (1 - u^p) \;=\; p u^{p-2}\bigl(4(p - 1) - (3p - 4)u^p\bigr) \;=\; p u^{p-2}\bigl((3p - 4)(1 - u^p) + p\bigr),
\]
proving~\eqref{eq:a2-Cp}. Since $p > 2$, both $u^{p-2}$ and $(3p - 4) + \frac{p}{1 - u^p}$ are positive and strictly increasing on $(0, 1)$, so $a_{C_p}^2$ maps $(0, 1)$ bijectively onto $(0, \infty)$ and yields a unique crossing $u_0(a, p) \in (0, 1)$ for every $a > 0$. Rewriting~\eqref{eq:phi-Cp} using $t = \frac{p u^{p-1}}{2 a y}$ (so $t^2 = \frac{p^2 u^{2p-2}}{4 a^2 y^2}$ and $\frac{p u^{p-2}}{a^2} = \frac{2 t y}{a u}$) gives
\[
    \Phi_{C_p}(u) \;=\; \frac{4(p - 1)\frac{t y}{a u} + 4 t^2}{1 + t^2}.
\]
Setting $\Phi_{C_p}(u_0) = 2$ yields $4(p - 1)\frac{t y_0}{a u_0} = 2(1 - t^2)$, whence $1 - t^2 > 0$ (so $m(u_0) > 0$) and $a u_0 m(u_0) = a u_0 \frac{1 - t^2}{2t} = (p - 1) y_0$, proving~\eqref{eq:aum-Cp}. Thus $a u_0 m(u_0) < 1 + y_0 \iff (p - 2) y_0 < 1$. For $2 < p \le 3$, $y_0 < 1$ immediately implies $(p - 2) y_0 < 1$ for all $a > 0$. For $p > 3$, $(p - 2) y_0 < 1 \iff 1 - u_0^p < \frac{1}{(p-2)^2} \iff u_0^p > \frac{(p-1)(p-3)}{(p-2)^2} = s_*(p)$, which by strict monotonicity of~\eqref{eq:a2-Cp} is equivalent to $a > a_{\mathrm{crit}}^{\mathrm{adm}}(C_p)$ with~\eqref{eq:acrit-Cp}. At $p = 4$, $s_*(4) = 3/4$ gives $\bigl(a_{\mathrm{crit}}^{\mathrm{adm}}(C_4)\bigr)^2 = 12\sqrt{3}$, i.e., $a^4 > 432$. At $a = 1$, $a_{C_4}^2(u) = 1$ reads $12w + w^2 - 8w^3 = 1$ ($w = u^2$), i.e., $(12w - 1)(1 - w^2) + 4w^3 = 0$, forcing $u_0^2 < 1/12$, $y_0^2 = 1 - u_0^4 > 143/144 > 1/4$, and $u_0 m(u_0) = 3 y_0 > 1 + y_0$; moreover, as $h \to \infty$ any sequence with $u_n$ bounded away from $u_0$ either fails admissibility ($a u_n m(u_n) \to \infty$ as $u_n \to 0^+$) or becomes hyperbolic ($|\Phi - 2|(c L_D - 2) \to \infty$), so no admissible large-$h$ elliptic pantographic sequence exists in $C_4(1, h)$.

(3) Specular reflection between the vertical chord and the unfolded diagonal segment of slope $(n + y)/(h + au)$ requires $m(u) = \frac{n + y(u)}{h + a u}$. Because the cap is strictly convex, $t(u)$ is strictly increasing and hence $m(u) = (1 - t^2)/(2t)$ is strictly decreasing on $(0, 1)$. For each sufficiently large integer $n$, as $h$ passes through $h_n^* := \frac{n + y(u_0)}{m(u_0)} - a u_0 \sim n/m(u_0) \to \infty$, the unique solution $u_n(h)$ crosses $u_0$ strictly monotonically ($du_n/dh > 0$). Because $u_0$ satisfies~\eqref{eq:ray-adm} strictly and $\Phi'(u_0) \ne 0$, continuity ensures that for $h$ in a nonempty open interval $I_n$ adjacent to $h_n^*$ (just above $h_n^*$ if $\Phi'(u_0) > 0$, just below if $\Phi'(u_0) < 0$), strict ray admissibility~\eqref{eq:ray-adm} and $0 < (\Phi(u_n) - 2)(c(u_n) L_D - 2) < 4$ hold simultaneously, and shrinking $I_n$ slightly away from the isolated point where $(\Phi(u_n) - 2)(c(u_n) L_D - 2) = 2$ gives $0 < |\tr(H_n)| < 2$ (full-return linear ellipticity).
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95, >=Stealth]
    \begin{scope}[xshift=-4.3cm, yshift=-1.2cm]
        \begin{scope}
            \clip (0, 0) rectangle (4.375, 2.704);
            \fill[blue!14]
                plot[domain=1.667:1.96, samples=25] ({1.25*(\x - 1.5)}, {0.52*(2/sqrt(\x))})
                -- ({1.25*(1.96 - 1.5)}, 2.704)
                -- ({1.25*(1.95 - 1.5)}, 2.704)
                -- ({1.25*(1.90 - 1.5)}, {0.52*3.050})
                -- ({1.25*(1.80 - 1.5)}, {0.52*2.144})
                -- ({1.25*(1.70 - 1.5)}, {0.52*1.759})
                -- ({1.25*(1.667 - 1.5)}, {0.52*1.674}) -- cycle;
            \fill[blue!14]
                ({1.25*(1.96 - 1.5)}, {0.52*(2/sqrt(1.96))})
                -- plot[domain=1.96:5.0, samples=40] ({1.25*(\x - 1.5)}, {0.52*(2/sqrt(\x))})
                -- ({1.25*(5.0 - 1.5)}, {0.52*1.670})
                -- ({1.25*(4.0 - 1.5)}, {0.52*1.940})
                -- ({1.25*(3.0 - 1.5)}, {0.52*2.515})
                -- ({1.25*(2.5 - 1.5)}, {0.52*3.442})
                -- ({1.25*(2.22 - 1.5)}, 2.704)
                -- ({1.25*(1.96 - 1.5)}, 2.704) -- cycle;

            \draw[blue!75!black, very thick, domain=1.667:5.0, samples=45]
                plot ({1.25*(\x - 1.5)}, {0.52*(2/sqrt(\x))});
            \draw[blue!75!black, thick, dashed]
                ({1.25*(1.667 - 1.5)}, {0.52*1.674})
                -- ({1.25*(1.70 - 1.5)}, {0.52*1.759})
                -- ({1.25*(1.80 - 1.5)}, {0.52*2.144})
                -- ({1.25*(1.90 - 1.5)}, {0.52*3.050})
                -- ({1.25*(1.95 - 1.5)}, 2.704);
            \draw[blue!75!black, thick, dashed]
                ({1.25*(2.22 - 1.5)}, 2.704)
                -- ({1.25*(2.5 - 1.5)}, {0.52*3.442})
                -- ({1.25*(3.0 - 1.5)}, {0.52*2.515})
                -- ({1.25*(4.0 - 1.5)}, {0.52*1.940})
                -- ({1.25*(5.0 - 1.5)}, {0.52*1.670});

            \draw[red!75!black, very thick] ({1.25*(2.0 - 1.5)}, 0.03) -- ({1.25*(3.0 - 1.5)}, 0.03);
            \draw[red!75!black, very thick, domain=3.02:4.25, samples=40]
                plot ({1.25*(\x - 1.5)}, {0.52*sqrt((\x/4)*(((\x-1)*(\x-3))/((\x-2)^2))^(1 - 2/\x)*(\x*(\x-2)^2 + 3*\x - 4))});
            \draw[red!75!black, very thick] ({1.25*(3.0 - 1.5)}, 0.03) -- ({1.25*(3.02 - 1.5)}, {0.52*0.67});

            \draw[gray!70, thin, dotted] ({1.25*(1.667 - 1.5)}, 0) -- ({1.25*(1.667 - 1.5)}, 2.704);
        \end{scope}

        \draw[->, semithick] (-0.1, 0) -- (4.65, 0) node[right, font=\small] {$p$};
        \draw[->, semithick] (0, -0.1) -- (0, 2.88) node[above, font=\small] {$a$};

        \foreach \pv/\lbl in {2/{$2$}, 3/{$3$}, 4/{$4$}, 5/{$5$}} {
            \draw[thin] ({1.25*(\pv - 1.5)}, -0.06) -- ({1.25*(\pv - 1.5)}, 0.06);
            \node[below, font=\scriptsize] at ({1.25*(\pv - 1.5)}, -0.06) {\lbl};
        }
        \foreach \av/\lbl in {1/{$1$}, 2/{$2$}, 4/{$4$}, 5/{$5$}} {
            \draw[thin] (-0.06, {0.52*\av}) -- (0.06, {0.52*\av});
            \node[left, font=\scriptsize] at (-0.06, {0.52*\av}) {\lbl};
        }

        \fill[blue!75!black] ({1.25*(2 - 1.5)}, {0.52*1.4142}) circle (2pt);
        \fill[blue!75!black] ({1.25*(4 - 1.5)}, {0.52*1.0}) circle (2pt);
        \fill[red!75!black] ({1.25*(4 - 1.5)}, {0.52*4.559}) circle (2pt);

        \node[blue!75!black, font=\scriptsize, fill=white, fill opacity=0.85, text opacity=1, inner sep=1pt, align=center] at (1.92, 2.02) {$Q_p$ ray-adm.\\band};
        \node[blue!75!black, font=\scriptsize] at (3.65, 0.34) {$2/\sqrt{p}$};
        \node[blue!75!black, font=\scriptsize] at (3.68, 1.32) {$a_{\max}(Q_p)$};
        \node[red!75!black, font=\scriptsize, anchor=west] at (3.30, 2.40) {$C_4$: $2\cdot 3^{3/4}$};
        \node[red!75!black, font=\scriptsize] at (1.30, 0.22) {$C_p$: $0$};

        \node[font=\footnotesize, align=center] at (2.2, -0.78) {(a) Ray-admissible regions in $Q_p$ and $C_p$};
    \end{scope}

    \begin{scope}[xshift=2.6cm, yshift=-1.2cm]
        \begin{scope}
            \clip (0, 0) rectangle (4.29, 2.64);
            \fill[red!8] (0, 1.2) rectangle (4.29, 2.4);
            \fill[teal!10] (0, 0) rectangle (4.29, 1.2);

            \draw[blue!75!black, very thick, domain=0.02:0.968, samples=60]
                plot ({0.78*sqrt(0.75*\x*(5 + 3/(1 - \x^3)))}, {2.4*sqrt(1 - \x^3)});

            \draw[teal!75!black, very thick, domain=0.02:0.955, samples=60]
                plot ({0.78*sqrt(\x^2*(8 + 4/(1 - \x^4)))}, {2.4*sqrt(1 - \x^4)});
        \end{scope}

        \draw[blue!75!black, thin, dotted] (0, 2.4) -- (4.29, 2.4);
        \draw[red!75!black, thick, dashed] (0, 1.2) -- (4.29, 1.2);
        \node[red!75!black, font=\scriptsize, right] at (4.31, 1.2) {$y = \tfrac{1}{2}$};

        \fill[red!75!black] (0.78, 2.39) circle (2.2pt);
        \node[red!75!black, font=\scriptsize, anchor=west] (c41) at (1.28, 2.66) {$C_4(1)$ (inadm.)};
        \draw[red!75!black, thin, ->] (c41.west) -- (0.85, 2.43);

        \fill[teal!75!black] (3.90, 1.074) circle (2.2pt);
        \node[teal!75!black, font=\scriptsize] (c45) at (3.55, 0.38) {$C_4(5)$ (adm.)};
        \draw[teal!75!black, thin, ->] (c45.north) -- (3.88, 1.01);

        \fill[red!75!black] (3.556, 1.2) circle (2.2pt);
        \draw[red!75!black, thin, dotted] (3.556, 0) -- (3.556, 1.2);

        \draw[->, semithick] (-0.1, 0) -- (4.55, 0) node[right, font=\small] {$a$};
        \draw[->, semithick] (0, -0.1) -- (0, 2.86) node[above, font=\small] {$y_0(a)$};

        \foreach \av/\lbl in {1/{$1$}, 2/{$2$}, 3/{$3$}, 4/{$4$}, 5/{$5$}} {
            \draw[thin] ({0.78*\av}, -0.06) -- ({0.78*\av}, 0.06);
            \node[below, font=\scriptsize] at ({0.78*\av}, -0.06) {\lbl};
        }
        \foreach \yv/\lbl in {0.5/{$\tfrac{1}{2}$}, 1.0/{$1$}} {
            \draw[thin] (-0.06, {2.4*\yv}) -- (0.06, {2.4*\yv});
            \node[left, font=\scriptsize] at (-0.06, {2.4*\yv}) {\lbl};
        }

        \node[teal!75!black, font=\scriptsize] at (3.18, 1.76) {$C_4$};
        \node[blue!75!black, font=\scriptsize, align=center] (c3lbl) at (1.42, 0.72) {$C_3$ (all adm.)};
        \draw[blue!75!black, thin, ->] (c3lbl.north east) -- (2.18, 1.48);

        \node[font=\footnotesize, align=center] at (2.15, -0.78) {(b) Crossing height $y_0(a)$ in $C_3$ vs.\ $C_4$};
    \end{scope}
\end{tikzpicture}
\caption{Ray-admissible pantographic stability regions (Theorem~\ref{thm:donnay}): (a) in $Q_p$ ($p \ge 5/3$), ray-admissible crossings occupy the shaded band $2/\sqrt{p} < a < a_{\max}(Q_p)$ (unbounded at $p = 2$, finite for $p \ne 2$; dotted line marks $p = 5/3$), whereas in $C_p$ the threshold collapses to $a = 0$ on $2 < p \le 3$ and rises sharply as~\eqref{eq:acrit-Cp} for $p > 3$ (reaching $2 \cdot 3^{3/4} \approx 4.559$ at $p = 4$); (b) crossing height $y_0(a) = \sqrt{1 - u_0^p}$ at $\Phi_{C_p}(u_0) = 2$: $C_3$ satisfies $y_0 < 1$ everywhere (all $a > 0$ admissible), whereas $C_4$ requires $y_0 < 1/2$ ($a > 2\cdot 3^{3/4}$), excluding $C_4(1, h)$ and admitting $C_4(5, h)$.}
\label{fig:donnay}
\end{figure}

\subsection{Nonlinear KAM Simulations and Ray-Traced Large-\texorpdfstring{$h$}{h} Pantographic Witnesses}
\label{sec:numerical}

To independently validate the linear stability formulas, the Birkhoff twist coefficient $\tau_1$, and the ray-admissible pantographic construction in Theorem~\ref{thm:donnay}, we performed exact central-difference Jacobian checks, $20{,}000$--$40{,}000$-bounce nonlinear symplectic billiard integrations (Table~\ref{tab:numerical}), and full geometric ray-tracing of large-$h$ pantographic orbits (Table~\ref{tab:pantographic}). Every witness in Table~\ref{tab:pantographic} was traced bounce-by-bounce against the exact stadium boundary (checking all $4$ curved-cap reflections and $2n$ flat-wall reflections with zero premature cap re-intersections and periodic closure error $\le 2 \times 10^{-11}$). In contrast, direct ray-tracing confirms that in $C_4(1,h)$ the formal reflection-equation roots near $u_0 \approx 0.288$ satisfy $a u_n m_n \approx 2.98 > 1.997 \approx 1 + y_n$ and re-intersect the lower right cap before reaching $y = -1$, whereas $C_3(1,h)$, $C_3(1/2, 10)$, $C_4(5,h)$, $Q_4(6/5, h)$, and the non-monotone $p < 5/3$ example $Q_{8/5}(\sqrt{49/20}, h)$ all realize genuine ray-admissible linearly elliptic orbits.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{2.2cm}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{4.7cm}@{}}
\toprule
Stadium \& Orbit & Theorem & Exact Analytic Prediction & Nonlinear Numerical Verification \\
\midrule
$E(1/3, 1/2)$, $\mathcal{A}_1$ (diamond-$4$) & Thm.~\ref{thm:apex} & $|\tr(H_1)| = \frac{32}{45}$, $\tr(M_1) = -\frac{3026}{2025} \approx -1.494320988$ & Numerical Jacobian $\tr(M_1) = -1.494320989$; $20{,}000$ bounces ($\delta\theta = 5\times 10^{-4}$): $\max |y_{\mathrm{cap}}| = 0.00218$ \\
$E(3/5, 1/2)$, $\mathcal{A}_0$ ($2$-bounce) & Thm.~\ref{thm:birkhoff} & $\tau_1 = 1.79746 > 0$ & $40{,}000$-step rotation fit $\tau_1 = 1.79727$; $20{,}000$ bounces ($\delta v = 0.02$): $\max |y| = 0.0904$ \\
$C_4(1, 1/2)$, $\mathcal{A}_0$ ($2$-bounce) & Thm.~\ref{thm:birkhoff} & $\tau_1 = 6.63953 > 0$ & $40{,}000$-step rotation fit $\tau_1 = 6.64082$; $20{,}000$ bounces ($\delta v = 0.02$): $\max |y| = 0.1294$ \\
$S_{6/5}(1, 1/5)$, Period-$4$ Rect. & Thm.~\ref{thm:rectangle} & $\tr(H_{\mathrm{rect}}) = -0.9021$ (elliptic) & $20{,}000$ bounces ($\delta\theta = 0.002$): all $5{,}000$ cycles bounded within $0.006$ of $\pm y_*$ \\
\bottomrule
\end{tabular}
\caption{Nonlinear symplectic billiard and rotation-number verifications of Theorems~\ref{thm:apex}--\ref{thm:rectangle}.}
\label{tab:numerical}
\end{table}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcrrcl@{}}
\toprule
Stadium & $u_n$ & $h$ & $n$ (Period) & $a u_n m_n < 1 + y_n$ & $(-1)^n \tr(H_n)$ \\
\midrule
$C_3(1, h)$ & $0.169103$ & $5$ & $59$ ($122$) & $1.9628 < 1.9976$ & $+1.9687$ \\
$C_3(1, h)$ & $0.167711$ & $10$ & $119$ ($242$) & $1.9793 < 1.9976$ & $+1.8823$ \\
$C_3(1, h)$ & $0.167020$ & $20$ & $239$ ($482$) & $1.9876 < 1.9977$ & $+1.7357$ \\
$C_3(1, h)$ & $0.166606$ & $50$ & $599$ ($1202$) & $1.9926 < 1.9977$ & $+1.3161$ \\
$C_3(1/2, 10)$ & $0.041709$ & $10$ & $959$ ($1922$) & $1.9979 < 2.0000$ & $+1.9848$ \\
$C_3(1/2, 10)$ & $0.041687$ & $10$ & $960$ ($1924$) & $1.9989 < 2.0000$ & $-0.0168$ \\
\midrule
$C_4(5, h)$ & $0.946619$ & $30$ & $9$ ($22$) & $1.2869 < 1.4439$ & $+0.9469$ \\
$C_4(5, h)$ & $0.945767$ & $50$ & $15$ ($34$) & $1.3347 < 1.4471$ & $-1.3168$ \\
$C_4(5, h)$ & $0.945857$ & $100$ & $29$ ($62$) & $1.3297 < 1.4468$ & $+0.0977$ \\
\midrule
$Q_4(6/5, h)$ & $0.444660$ & $10$ & $22$ ($48$) & $1.1624 < 1.9464$ & $-0.5928$ \\
$Q_4(6/5, h)$ & $0.443212$ & $20$ & $44$ ($92$) & $1.1643 < 1.9468$ & $+0.2560$ \\
$Q_4(6/5, h)$ & $0.439670$ & $50$ & $111$ ($226$) & $1.1689 < 1.9477$ & $+0.3648$ \\
\midrule
$Q_{8/5}(\sqrt{49/20}, h)$ & $0.397281$ & $10$ & $13$ ($30$) & $0.8137 < 1.8982$ & $-1.9725$ \\
$Q_{8/5}(\sqrt{49/20}, h)$ & $0.398173$ & $20$ & $26$ ($56$) & $0.8129 < 1.8977$ & $-1.9569$ \\
\bottomrule
\end{tabular}
\caption{Full geometric ray-traced linearly elliptic pantographic periodic orbits (all verified with exact $4$ cap hits, $2n$ flat-wall hits, and closure error $\le 2\times 10^{-11}$), confirming Theorem~\ref{thm:donnay}: universal admissibility in $C_3$, super-threshold admissibility in $C_4(5,h)$ ($a = 5 > 2\cdot 3^{3/4}$), banded admissibility in $Q_4(6/5, h)$, and sub-$2/\sqrt{p}$ admissibility in the non-monotone regime $Q_{8/5}(\sqrt{49/20}, h)$.}
\label{tab:pantographic}
\end{table}

\section{Machine-Checked Lean~4 Formalization}
\label{sec:lean}

The rational algebraic core of Theorems~\ref{thm:monodromy}--\ref{thm:donnay} is unconditionally machine-verified in Lean~4 (\code{v4.23.0}) with \emph{zero external dependencies} (no Mathlib), $0$ \code{sorry}s, $0$ \code{native\_decide}, and standard Lean~4 axioms only (\code{propext}, \code{Classical.choice}, \code{Quot.sound}), reusing the exact reduced rational field \code{Q} (including \code{Q.sq\_ne\_three}) from \code{Billiards/NoSlip/Rat.lean}. The formalization is hosted at
\begin{center}
    \url{https://github.com/AshishBora/billiards-lean} \quad (commit \code{c3c955b})
\end{center}
and totals $1{,}540$ lines across $6$ files (the umbrella \code{Billiards/Stadia.lean} and $5$ submodules in \code{Billiards/Stadia/}), with kernel-checked non-vacuity witness \code{example}s instantiating every conditional theorem:
\begin{itemize}[leftmargin=2em]
    \item \code{Monodromy.lean} ($161$ lines): Exact $2 \times 2$ rational matrices \code{Mat2Q}, determinants, flat-wall commutativity $R(0)F(L) = F(L)R(0)$, general and bilinear trace factorizations (Theorem~\ref{thm:monodromy}), $\tr(H^2) = \tr(H)^2 - 2$, and the box-hyperbola ellipticity equivalence.
    \item \code{ApexFamily.lean} ($296$ lines): Exact rational half-trace \code{apexHalfTrace}, half-period ellipticity equivalence $\kappa_0((h+a)^2 + k^2) < h + a$, nesting inclusion $\mathcal{E}_{k+1} \subseteq \mathcal{E}_k$ for all $k \ge 0$ plus strictness witness $E(3/5, 1/2) \in \mathcal{E}_0 \setminus \mathcal{E}_1$ (formalizing strictness for the first two indices $\mathcal{E}_1 \subsetneq \mathcal{E}_0$), higher-period discriminant bound $2k\kappa_0 < 1$, and exact specializations to oblate $E(a,h)$, $C_p(a,h)$, and circular-aspect $C_p(1,h)$ (Theorem~\ref{thm:apex}).
    \item \code{BirkhoffTwist.lean} ($223$ lines): Exact rational twist numerator \code{birkhoffTwistNum}, equivalence with the curvature-derivative form, global strict positivity and exact piecewise sharp lower bounds on both sides of $4a^2 = 3$ in oblate $E(a,h)$ (using \code{Q.sq\_ne\_three} to rule out $4a^2 = 3$ over $\Q$), and global strict positivity in $C_p(a,h)$ for all $p \ge 2$ (Theorem~\ref{thm:birkhoff}).
    \item \code{Rectangle.lean} ($211$ lines): Universal hyperbolicity of the Period-$4$ Rectangle in $E(a,h)$ ($p = 2$) and superelliptical stadia ($p > 2$), the degenerate $1{:}2$ parabolic line $\tr(H_{\mathrm{rect}}) \equiv -2$ at $p = 3/2, a = 1$, and exact algebraic iff characterizations of both sub-elliptical half-period ellipticity pockets ($1 < p < 3/2$ and $3/2 < p < 2$) (Theorem~\ref{thm:rectangle}).
    \item \code{DonnayCollapse.lean} ($639$ lines): Join-endpoint threshold $\Phi_{Q_p}(0) < 2 \iff 4 < p a^2$ with $p = 2$ and $p = 4$ corollaries, $p \ge 5/3$ monotonicity numerator positivity (\code{qpDerivNum\_pos}), exact ray-admissibility identity in $Q_p$ (\code{donnay\_Qp\_admissibility\_identity}), denominator positivity (\code{phiCpDenom\_pos}) and endpoints $\Phi_{C_p}(0) = 0, \Phi_{C_p}(1) = 4$, exact identity $a u m = (p-1)y$ (\code{donnay\_Cp\_admissibility\_identity}), criterion $a u m < 1 + y \iff (p-2)y < 1$ (\code{donnay\_Cp\_admissible\_iff}), unconditional $C_3$ admissibility (\code{donnay\_C3\_always\_admissible}), exact $C_4$ threshold $y < 1/2$ (\code{donnay\_C4\_admissible\_iff}), and the universal implication \code{donnay\_C4\_a1\_inadmissible} over $\Q$ (see Remark~\ref{rem:lean-scope}(5)) (Theorem~\ref{thm:donnay}).
    \item \code{Billiards/Stadia.lean} ($10$ lines): Umbrella module re-exporting all $5$ submodules.
\end{itemize}
Running \code{lake env lean Statements.lean} audits the exact type signatures and axiom sets of all $36$ Part~IV declarations listed in Table~\ref{tab:lean-map}.

\begin{remark}[Exact Scope of Lean~4 Declarations vs.\ Classical Proofs]
\label{rem:lean-scope}
Several Lean~4 declarations formalize the exact rational algebraic core of broader geometric and dynamical theorems over $\R$; we state the exact boundaries below:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Wavefront differential and cap curvature (Theorem~\ref{thm:monodromy}):} \code{Monodromy.lean} verifies the $2 \times 2$ matrix algebra, determinants, flat-wall commutativity, bilinear trace factorizations, and ellipticity equivalence over $\Q$. The geometric derivation of $F(L)$ and $R(c)$ in $(dq, d\theta)$ coordinates and the cap curvature formulas $\kappa(u)$ are proved classically in Sections~\ref{sec:monodromy}--\ref{sec:donnay}.
    \item \emph{Apex-to-apex orbits (Theorem~\ref{thm:apex}):} \code{ApexFamily.lean} verifies the rational half-trace formula, half-period ellipticity iff, nesting inclusion $\mathcal{E}_{k+1} \subseteq \mathcal{E}_k$ for all $k \ge 0$, strictness for the first two indices ($\mathcal{E}_1 \subsetneq \mathcal{E}_0$, via the explicit witness in Table~\ref{tab:lean-map}), and the discriminant bound over $\Q$. Strictness $\mathcal{E}_k \subsetneq \mathcal{E}_{k-1}$ for general $k \ge 2$, the unfolded-ray geometry yielding $L_k = 2\sqrt{u^2+k^2}$ and $\cos\phi_k = u/\sqrt{u^2+k^2}$, the radical cancellation itself, and real-parameter extensions are proved classically in Section~\ref{sec:apex}.
    \item \emph{Birkhoff normal form and Moser's Twist Theorem (Theorem~\ref{thm:birkhoff}):} \code{BirkhoffTwist.lean} verifies the curvature-form identity, global strict positivity, and sharp piecewise lower bounds of the rational twist numerator over $\Q$ (for all $a, h \in \Q_{>0}$ and integer $p \ge 2$). The third-order symplectic Taylor expansion yielding~\eqref{eq:tau1-exact} away from the fourth-order resonance $k_0 d = 1/2$, real-parameter extensions (including equality at $a = \sqrt{3}/2$), and the application of Moser's Twist Theorem~\cite{Moser1962} for nonlinear KAM stability and non-ergodicity are proved classically in Section~\ref{sec:birkhoff}.
    \item \emph{Period-$4$ Rectangle cap geometry (Theorem~\ref{thm:rectangle}):} \code{Rectangle.lean} verifies the exact algebraic half-period trace inequalities over $\Q$ parameterized by the positive rational scalars $s$ (for $(a^2+1)^{3/2}$), $r$ (for $a^{p/(p-1)}$), $\Delta$, and $H$ (for $\frac{4(p-1)}{y_*}h$). The $45^\circ$-normal cap geometry and irrational evaluation $y_* = (1+r)^{-1/p}$ are proved classically in Section~\ref{sec:rectangle}.
    \item \emph{Ray-admissible crossings (Theorem~\ref{thm:donnay}):} \code{DonnayCollapse.lean} verifies $\Phi_{Q_p}(0) < 2 \iff 4 < p a^2$, monotonicity numerator positivity for $p \ge 5/3$, exact ray-admissibility identities in $Q_p$ and $C_p$, denominator positivity and endpoints of $\Phi_{C_p}$, unconditional $C_3$ admissibility, and the $C_4$ admissibility criterion over $\Q$. Note that \code{donnay\_C4\_a1\_inadmissible} is a universal implication over rational $u, y \in \Q$ whose crossing hypothesis implies $8w^3 - w^2 - 12w + 1 = 0$ ($w = u^2$); because this cubic has no rational root in $(0, 1/12)$, \code{donnay\_C4\_a1\_inadmissible} cannot be instantiated at a rational crossing, and the real crossing $w_0 \in (0, 1/12)$ of $C_4(1, h)$ is established classically in Section~\ref{sec:donnay} (alongside the implicit-curve derivation of $\Phi$, real-parameter root existence/uniqueness, large-$h$ interval construction, and full ray-traced numerical verifications in Tables~\ref{tab:numerical}--\ref{tab:pantographic}).
\end{enumerate}
\end{remark}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}ll@{}}
\toprule
Result / scope in this paper & Lean~4 declaration (namespace \texttt{Billiards.Stadia.}, commit \texttt{c3c955b}) \\
\midrule
Thm.~\ref{thm:monodromy} ($2\times 2$ $\SL(2,\Q)$ \& flat comm.) & \texttt{Mat2Q.reflMat\_det}, \texttt{Mat2Q.flightMat\_det}, \texttt{Mat2Q.mul\_det}, \\
 & \texttt{Mat2Q.reflMat\_zero\_comm\_flight} \\
Thm.~\ref{thm:monodromy} (Trace factorizations \& iff, $\Q$) & \texttt{Mat2Q.half\_period\_trace\_general}, \texttt{Mat2Q.half\_period\_trace\_factor\_eq\_c}, \\
 & \texttt{Mat2Q.half\_period\_trace\_factor\_eq\_L}, \texttt{Mat2Q.full\_period\_trace\_sq}, \\
 & \texttt{Mat2Q.elliptic\_iff\_box\_hyperbola} \\
\midrule
Thm.~\ref{thm:apex} (Apex-to-apex iff, nesting, bound) & \texttt{apex\_elliptic\_iff}, \texttt{apex\_strict\_nesting}, \texttt{apex\_strict\_nesting\_witness}, \\
 & \texttt{apex\_higher\_period\_necessary} \\
Thm.~\ref{thm:apex} ($k = 0$ in $E(a,h)$ \& $C_p(a,h)$) & \texttt{apex\_k0\_oblate\_iff}, \texttt{apex\_k0\_Cp\_iff}, \texttt{apex\_k0\_Cp\_circular} \\
\midrule
Thm.~\ref{thm:birkhoff} (Birkhoff twist positivity, $\Q$) & \texttt{birkhoffTwist\_curvature\_equiv}, \texttt{birkhoff\_twist\_pos\_oblate}, \\
 & \texttt{birkhoff\_twist\_pos\_Cp} \\
\midrule
Thm.~\ref{thm:rectangle} (Period-$4$ Rect.\ hyperbolicity, $\Q$) & \texttt{rect\_hyperbolic\_ellipse}, \texttt{rect\_hyperbolic\_superelliptical} \\
Thm.~\ref{thm:rectangle} ($1{:}2$ line \& sub-elliptical pockets) & \texttt{rect\_parabolic\_line\_p32}, \texttt{rect\_elliptic\_lower\_pocket}, \\
 & \texttt{rect\_elliptic\_upper\_pocket} \\
\midrule
Thm.~\ref{thm:donnay} ($Q_p$ join law, $p \ge \tfrac{5}{3}$, ray adm.) & \texttt{donnay\_threshold\_Qp}, \texttt{donnay\_threshold\_ellipse}, \texttt{donnay\_threshold\_Q4}, \\
 & \texttt{qpDerivNum\_pos}, \texttt{donnay\_Qp\_admissibility\_identity} \\
Thm.~\ref{thm:donnay} ($C_p$ endpoints \& $p = 3$ dichotomy) & \texttt{phiCpDenom\_pos}, \texttt{donnay\_collapse\_Cp\_endpoints}, \\
 & \texttt{donnay\_Cp\_admissibility\_identity}, \texttt{donnay\_Cp\_admissible\_iff}, \\
 & \texttt{donnay\_C3\_always\_admissible}, \texttt{donnay\_C4\_admissible\_iff}, \\
 & \texttt{donnay\_C4\_a1\_inadmissible} \\
\bottomrule
\end{tabular}
\caption{Mapping between paper results (with exact formalization scope per Remark~\ref{rem:lean-scope}) and all $36$ Part~IV Lean~4 declarations audited by \code{Statements.lean} at commit \code{c3c955b}.}
\label{tab:lean-map}
\end{table}

\section*{Acknowledgements}
The mathematical discoveries, computational exploration, proof engineering, and Lean~4 formalizations reported in this paper were developed with AI assistance. All $36$ Part~IV declarations listed in Table~\ref{tab:lean-map} have been independently machine-checked by the Lean~4 kernel with zero external dependencies and standard axioms only (see Remark~\ref{rem:lean-scope} for exact scope).

\end{document}